\documentclass[11pt]{amsart}
\usepackage[OT1]{fontenc}
\usepackage{lmodern,fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem,needspace}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{15,45,135}
\usepackage[colorlinks=true,allcolors=linkblue,pdfusetitle]{hyperref}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[1]

\newcommand{\E}{\mathbb E}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\Ot}{\widetilde O}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}

\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}

\newcommand{\LL}{\mathsf L}
\newcommand{\PP}{\mathsf P}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\stitle}[1]{\par\Needspace{3\baselineskip}\medskip\noindent\textbf{#1}\ }
\title[Nearly linear local diffusion]{Nearly Linear Time for Local \texorpdfstring{$p$}{p}-Norm Diffusion}
\author{Rong-Hua Li}
\author{Quanqing Xu}
\author{Yichun Yang}
\author{Junjie Zhou}
\date{Research draft, December 2026}
\hypersetup{pdftitle={Nearly Linear Time for Local p-Norm Diffusion},
  pdfauthor={Rong-Hua Li, Quanqing Xu, Yichun Yang, Junjie Zhou},
  pdfsubject={Local graph algorithms, convex flows and terminal sparsification},
  pdflang={en-US},bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1}
\begin{document}
\begin{abstract}
We give a nearly linear time algorithm for local $p$-norm
flow diffusion for every fixed $p\ge1$. Given a nonnegative
integer supply of mass $\tau$ on an undirected graph, we
route it at cost $|f_e|^p/p$ per edge, allowing each vertex
to absorb up to its degree. For $p>1$ and $0<\delta\le1$
we return a feasible flow and a potential with primal--dual
gap at most $\delta$ in expected
$\tau\log^{O_p(1)}(2+\tau+1/\delta)$ arithmetic operations.
At $p=1$ we obtain an exact integral optimum in expected
$\tau\log^{O(1)}(2+\tau)$ time. Both algorithms are Las Vegas
and use $O_p(\tau)$ degree and neighbor queries on every
execution. These bounds include finding the relevant part
of the graph.

For $p>1$ we search by sending flow to the first vertices whose
adjacency lists are still closed. Comparing two absorption capacities
lets us use a homogeneous power cost throughout the search.
We divide a time interval into shorter intervals and compress the
old graph for each one. Only the cost of a change in the reference
flow incurs the compression loss. Uniform convexity bounds the sum
of these costs. The construction uses a coarse graph approximation
of the minimum $q$-energy with prescribed terminal values, where
$q=p/(p-1)$. At unit cost we route to the boundary by minimum-cost
flow before applying a short search there. The only optimization
primitive we need is integral minimum-cost flow on supplied graphs.
\end{abstract}
\maketitle
\noindent\textbf{AI disclosure.}
We used OpenAI's GPT-6.3-astra to develop the algorithms and proofs,
check individual arguments on small instances, and draft and revise
the manuscript. The model generated most of the text. The authors
have checked and understood parts of the work.
\par
\tableofcontents
\section{The problem and the result}\label{sec:problem}

How much work does it take to find the part of a graph used by a
diffusion? Consider a path with a large supply at its left endpoint.
As the supply travels to the right, every vertex absorbs up to its
degree. An algorithm that optimizes on the known part of the path and
then opens the next adjacency list can solve a linear number of
successively larger problems. Even a linear-time solver then gives a
quadratic bound.

At optimality every vertex with positive potential absorbs
its degree. Thus the degrees of these vertices sum to at most
the supply mass $\tau$. If we knew these vertices, we could
read all their lists in linear time in $\tau$. We
show that we can find a sufficient region, solve on it and
write both the flow and the potential using only a
polylogarithmic factor more work.

We study the flow diffusion of Fountoulakis, Wang and Yang~\cite{FWY}.
Fix an orientation of a connected, simple, unweighted undirected graph
$G=(V,E)$ on $n$ vertices. Write $Bf$ for net outflow,
$\partial x=B^\top x$ for potential drops, $d_v$ for degrees, and
$\vol(S)=\sum_{v\in S}d_v$. The input is a sparse list of nonzero
entries of $\Delta\in\mathbb Z_{\ge0}^V$ with
$1\le\tau=\sum_v\Delta_v<\vol(V)$. We minimize
\begin{equation}\label{eq:primal}
 P_p^*=\min_{Bf+a=\Delta,\ 0\le a\le d} J_p(f),
 \qquad J_p(f)=\sum_e |f_e|^p/p.
\end{equation}
Thus $p$ is the flow exponent. For $p>1$ put $q=p/(p-1)$ and
$h(t)=|t|^q/q$. For $p=1$ take $h=0$ on $[-1,1]$ and $+\infty$
elsewhere. The dual maximizes
\[
 \cD_p(x)=(\Delta-d)^\top x-\sum_e h(\partial_e x),\qquad x\ge0 .
\]

\begin{theorem}[Local diffusion]\label{thm:local}
Fix $p\ge1$ and $A>0$. For $0<\delta\le1$ and any
$N\ge2+\tau+\lceil 1/\delta\rceil$, a Las Vegas algorithm
returns a feasible $(f,a)$ and $x\ge0$ with
\[
              \cD_p(x)\le P_p^*\le J_p(f)\le\cD_p(x)+\delta .
\]
At $p=1$ all three vectors are integral and the gap is zero.
For every $p$ we have
\[
  \vol(\supp x)\le\tau,\qquad
  |\supp f|\le\tau,\qquad |\supp a|\le 3\tau .
\]
Counting label comparisons at unit cost, the work including
graph queries and writing the outputs is
\[
         \tau\log^{O_{p,A}(1)} N
\]
both in expectation and with probability at least $1-N^{-A}$.
The algorithm uses $O_p(\tau)$ graph queries on \emph{every}
execution. At $p=1$ set $\delta=1$.
\end{theorem}

Taking the smallest allowed $N$ gives an expected work bound
independent of graph size. Taking $N=2+n+\tau+\lceil1/\delta\rceil$
at $\delta\ge\tau^{-C}$ for fixed $C>0$ gives
$\tau\log^{O_{p,C,A}(1)}(2+n)$ work with probability at least
$1-n^{-A}$. The algorithm uses $N$ only to set its parameters.

We use the arithmetic model of~\cite{Local}. Degree and indexed
neighbor queries, arithmetic, comparisons, integer rounding,
evaluations of fixed powers and random draws cost one operation
each. We count dictionary operations, taking a comparison of
two vertex labels to have unit cost in the sharper expected bound.
The algorithm starts with the sources alone. A sparse vector
is zero off its list. All degrees refer to the input graph.
We store each list after opening it, querying degrees only for
sources and encountered labels. A nonempty open set has reached
the entire graph exactly when it has no closed neighbor, by
connectedness. This test needs no knowledge of $n$. The constants
can depend on $p$, in particular as $p$ tends to one.

The query bound is optimal up to constants. The one-round
construction of~\cite[Theorem~6.2]{Local} gives a static
$\Omega_p(\tau)$ expected query lower bound even for estimating
the optimum to additive error one from a single seed. There
is also a direct output lower bound. Place two units at each
of $k$ leaves of a star with $k+1$ leaves. Each of these
leaves must send at least one unit across its edge in every
feasible flow, and $\tau=2k$.

\stitle{Relation to previous results.}
The running time of Chen, Peng and Wang~\cite{CPW} for $p=2$ is
nearly linear in the size of the input graph. Li, Xu, Yang and
Zhou~\cite{Local} gave a local bound of
$\tau^{1+o(1)}\polylog n$ for the problem above. The improvement
here is to replace the subpolynomial overhead by a fixed power of
a logarithm. The algorithm of~\cite{Local} maintains a feasible flow as
it discovers vertices, using a dynamic minimum-ratio cycle
data structure. Our search can discard its flows after deciding
which lists to read. The optimization calls are all on fixed
graphs. In fact they reduce to integral minimum-cost flow on
instances of total size $\tau\log^{O_p(1)}N$ in expectation,
with $\log^{O_p(1)}N$ bits per numerical input. We use
Wice's recent minimum-cost flow bound~\cite{Wice} to obtain
the stated total time.

Cui, Wei and Yang~\cite{CWY} showed how to cross many layers of a
graph in one batch for local PageRank. We use their idea of running
a continuous clock on the boundary and their strategy of restoring
a graph at the end of a time interval. For a linear system the
effect of a block on an incoming supply is a linear map. A Schur
complement represents the block again by a quadratic graph energy.
For a nonquadratic power even a four-leaf star prevents this
exact reduction.

Indeed, eliminating its center leaves the energy
$\min_t\sum_{i=1}^4|x_i-t|^q$. If a weighted graph on the four
leaves represented it, we could average that graph over all
permutations. This would give equal edge weights. The ratio
of the energy at $(1,1,0,0)$ to that at $(1,0,0,0)$ would
then be $4/3$. Yet minimizing over $t$ gives the ratio
\[
       2\left(\frac{1+3^{-(p-1)}}2\right)^{1/(p-1)} .
\]
This is twice the power mean of $1$ and $1/3$ of order $p-1$.
By strict monotonicity it equals $4/3$ only at $p=2$.

We instead bound the cost of transporting the \emph{aggregate}
error in the boundary rates. This allows us to keep a few
interior vertices and to use a coarse approximation to the
energy. The main issue is to prevent its loss from accumulating
over the levels of the recursion.

\stitle{Application to local clustering.}
For $\vol(A)\le\vol(V)/2$ write $\phi(A)=|\partial A|/\vol(A)$,
where $\partial A$ denotes the cut. The sweep argument
of~\cite{FWY,Local} gives the following consequence.

\begin{corollary}\label{cor:sweep}
Fix $p>1$. Let $S$ be a nonempty seed set and $C$ a nonempty
target set, with
\[
 \vol(S\cap C)\ge\max\{\alpha\vol(C),\beta\vol(S)\},\qquad
 0<\alpha,\beta\le1,\qquad
 \tau=\lceil2/\alpha\rceil\vol(S)\le\vol(V)/2.
\]
Given $S,\alpha$ we can find a nonempty $A$ with
$\vol(A)\le\tau$ and
\[
          \phi(A)\le
          \frac{3q\,2^{1/p}}{\alpha\beta^{1/p}}\,
                       \phi(C)^{1-1/p}
\]
in the time of Theorem~\ref{thm:local}.
\end{corollary}
\begin{proof}
Set $\kappa=\lceil2/\alpha\rceil$ and $\Delta=\kappa d\one_S$.
At least $\vol(C)$ units must cross $\partial C$, so
$P_p^*\ge\vol(C)/(p\phi(C)^{p-1})$ by H\"older.
Here $\vol(C)\le\tau/2$. With gap $1/(2p)$ the returned
$x$ has $\cD_p(x)\ge P_p^*/2$ and already has support volume
at most $\tau$. Put $H=\sum_e|\partial_e x|^q$ and
$U=\sum_v d_v x_v^q$. Integrating over levels of $x^q$ and
using H\"older gives a nonempty level set with
\[
 \phi(A)\le\sum_{vw\in E}|x_v^q-x_w^q|/U\le q(H/U)^{1/q}.
\]
Also $(\Delta-d)^\top x\le\kappa\vol(S)^{1/p}U^{1/q}$.
Optimizing the dual on the ray through $x$ therefore gives
$\cD_p(x)\le\kappa^p\vol(S)(U/H)^{p-1}/p$.
Combine the inequalities and use $\vol(S)\le\vol(C)/\beta$.
Sort the positive entries and update the cut by each tied
group of vertices, reading only their lists.
\end{proof}

\subsection{How the search works}

An \emph{open} vertex is one whose adjacency list we have read.
In a restricted optimization the potential is zero at closed
vertices. They may receive more than their capacity. We call the
surplus there the \emph{excess}. We begin a stage by opening all
vertices that have excess, and then use that excess to explore the
graph before the next optimization. The search may read many
layers during a single stage.

\stitle{Which rows should we open?}
We send the excess to closed vertices and credit the amount
arriving at each of them. When the credits reach a vertex's
degree we open it. This pays for the lists we read. For progress,
we show that if the excess stays large, a noticeable fraction of
the credits must reach vertices that eventually have positive
potential. These vertices have a limited total budget. The
difficulty is to distinguish nearby useful vertices from nearby
vertices to which the optimal diffusion sends very little.

Consider two successive potentials $x$ and $x+y$. The change in
edge flow is
\[
                 h'(\partial x+\partial y)-h'(\partial x).
\]
The size of the change depends on the old drop even for fixed
$\partial y$. We compare two slightly different absorption
capacities. This gives two tests of the same edge at distinct
multiples of the old drop. Between them they bound the ordinary
power energy on a suitable set. As a result, the search itself
can always use the homogeneous cost $|f_e|^p$, even on old edges.
An entropy estimate bounds how often a stage can cause a large
fraction of the eventual price increase.

\stitle{How often should we solve?}
The search uses a flow of minimum norm to the current closed set,
with no absorption inside. Computing this flow at each opening is
too expensive. Instead divide a unit of time into $K$ pieces.
Solve once at the start of a piece and pass its exit rates to a
recursive call on a smaller graph. The change between consecutive
solutions $f_j,f_{j+1}$ is a feasible flow from one exit distribution
to the next. Uniform convexity gives
\[
 \frac1K\sum_{j<K}\|f_{j+1}-f_j\|
          \lesssim_p K^{-1/\max(2,p)}\|f_K\|.
\]
Only these changes have to pass through the compressed graph.
For example, suppose a subinterval opens many new rows but
its starting exit distribution already avoids them. The old
flow is still feasible, so the new minimum flow is identical
and there is nothing to charge to compression. In general we
can pay for a polylogarithmic distortion by choosing a
sufficiently large polylogarithmic $K$.

\stitle{Why only linearly many queries?}
Sources can differ greatly in how far they can afford to send
flow. We try low prices first. A source can send mass to a
private exit, in which case we try that mass again at the next
higher price. A unit spent on the graph is never tried again in
that stage. We prove that, unless the excess has already shrunk,
a constant fraction of the available mass reaches useful vertices
at some price. This allows us to divide the counter increments
by the number of stages. The time bound still pays for all the
subproblems, while the query bound charges each opening only once.

\stitle{How do we compress a power energy?}
We retain the terminals and a small fraction of the old vertices.
Given auxiliary edge lengths, we associate to each vertex a
distribution on retained values. Neighboring vertices either
have similar distributions or are close to their destinations.
We use this to construct a graph on the retained values, then
average over a sequence of length assignments. A short routing
argument bounds the cost on \emph{each} original edge, which is
essential for the time needed to find these assignments.

\stitle{How do we solve the smaller problems?}
For a current feasible flow $f$, put breakpoints on each edge
at distances $\rho,2\rho,4\rho,\ldots$ on either side of
$f_e$, where $\rho$ is the flow grid. Interpolate the cost
between consecutive breakpoints. For any feasible grid optimum
$g$, the midpoint $(f_e+g_e)/2$ can be bracketed by breakpoints
between $f_e$ and $g_e$. Convexity now gives a factor of two reduction
in cost error from one linear-cost solve, up to slope rounding.
This argument works even for the powers tending to one used
in our unit-cost search.

\stitle{Organization.}
Section~\ref{sec:pre} states the algorithmic tools. The local
argument in Section~\ref{sec:discovery} uses only an aggregate
bound on where the search sends its mass.
Section~\ref{sec:recursion} proves the bound by time subdivision
and accounts for opening rows in a compressed graph.
Sections~\ref{sec:game} and~\ref{sec:trace} construct the graph.
Section~\ref{sec:explicit} reduces power costs on a supplied
graph to integral minimum-cost flow by interpolation at the
midpoint of two flows.
Section~\ref{sec:transport} treats $p=1$. A minimum-cost
assignment pays for the part of each route already known.
We use the time division of Section~\ref{sec:recursion} only
for the remaining distance.
\section{Preliminaries and algorithmic tools}\label{sec:pre}

For $p>1$ a weighted graph with conductances $w_e>0$ has potential
energy and flow norm
\begin{equation}\label{eq:norms}
  \cE_w(x)=\sum_e w_e|\partial_e x|^q,\qquad
  \|f\|_w=\left(\sum_e w_e^{1-p}|f_e|^p\right)^{1/p}.
\end{equation}
The edge law is $F_w(x)_e=w_e h'(\partial_e x)$.
In particular $\|F_w(x)\|_w^p=\cE_w(x)$. We omit $w$ in the unit case. We use $\lesssim_p$ for an inequality
up to a constant depending only on $p$.

\subsection{Duality and restricted problems}

With capacities $c$ the unweighted problem replaces $d$ by $c$ in
both objectives. For an unrestricted potential its linear term in
the dual is $\Delta^\top x-c^\top x_+$. Clipping negative entries
to zero cannot decrease the dual value. Finite-dimensional convex
duality gives equality of the optimal values. Equivalently, one
can apply the optimality conditions for minimizing a convex function
over the polyhedron in~\eqref{eq:primal}. In the weighted case the
primal objective is $\|f\|_w^p/p$, the dual energy is $\cE_w(x)/q$,
and the gap at any feasible triple is
\begin{equation}\label{eq:gap}
 \sum_e\left(w_e^{1-p}|f_e|^p/p+w_e h(\partial_e x)
                         -f_e\partial_e x\right)
       +\sum_v(c_v-a_v)x_v.
\end{equation}
Each term is nonnegative. Thus at optimality the flow is $F_w(x)$
and positive prices imply full absorption. For the original problem
this gives $\vol(\supp x)\le\tau$. For $p=1$ the corresponding
statements hold with the indicator $h$ and a unit price drop along
any edge carrying positive flow.

For a differentiable convex function on scalars or vectors put
$D_g(a,b)=g(a)-g(b)-\nabla g(b)^\top(a-b)$ and
$S_g(a,b)=D_g(a,b)+D_g(b,a)$. For $h(t)=|t|^q/q$ we use
\begin{equation}\label{eq:bregman-power}
 D_h(a,b)\asymp_q S_h(a,b)\asymp_q
 (a-b)^2(|a|+|b|)^{q-2}\asymp_q
 (|a|^{q/2}\sgn a-|b|^{q/2}\sgn b)^2 .
\end{equation}
Use zero at the origin. This follows by homogeneity and compactness
on $|a|+|b|=1$, taking limits on the diagonal. In particular $S_h$
satisfies a triangle inequality up to a constant factor. The same
statements apply with exponent $p$.

For a proper open set $H$ maximize the dual with $x=0$ off $H$.
This is the \emph{restricted} problem. Strict convexity of the edge
energy with a zero in every component gives uniqueness. The known
graph consists of the open vertices, their neighbors, all sources
and the edges incident to the open set. We can solve on it with
capacity $\tau+1$ at every closed vertex. Indeed each component
has such a vertex by connectedness, and these vertices must have
price zero. On this graph and in the following local analysis
write
\[
      a(x)=\Delta-BF(x),\qquad b_c(x)=(a(x)-c)_+ .
\]
Loads are nonnegative everywhere and the excess $b_c(x)$ is
supported off $H$. The optimal flow follows strictly decreasing
prices, so every magnitude is at most $\tau$.

\begin{lemma}\label{lem:monotone}
For a fixed capacity, enlarging $H$ increases the price and the
truncated load $\min(a(x),c)$ coordinatewise, and decreases the
total excess. For fixed $H$, increasing the capacity decreases
the price and the excess coordinatewise.
\end{lemma}
\begin{proof}
Compare an old solution to one with more open vertices or smaller
capacities. On the set where the old price is strictly larger, the
old divergence equals $\Delta-c$ and the new divergence is at least
$\Delta-c$. This contradicts strict monotonicity on the edges
leaving that set, unless it is empty. It cannot be the whole graph
since the old price has a zero. At fixed capacity a vertex still
at zero only gains incoming flow, and one at a positive price is
saturated. The total excess is $\tau$ minus the sum of truncated
loads. At fixed $H$ the second assertion follows from the price
comparison at the closed vertices.
\end{proof}

\begin{lemma}[Repair on a forest]\label{lem:forest}
Assume the total supply in each component is at most its
capacity. Given any flow $f$, set $a=\Delta-Bf$ and let $r$
be the sum of the distances of $a_v$ to $[0,c_v]$. In linear
time we can restore feasibility by changing each edge by at
most $r$. If $f,\Delta,c$ lie on a common grid, so does the
result.
\end{lemma}
\begin{proof}
In each component clip to the intervals and then rebalance
greedily inside them until the absorptions sum to the supply
again. The component totals make this possible. The total
absolute change is at most $2r$. The change sums to zero on each
tree of a spanning forest, so we can route its negative from the
leaves up. Every subtree imbalance has magnitude at most $r$.
All the operations preserve the grid.
\end{proof}

\subsection{The subroutines and their guarantees}

Use the parameter $N$ of Theorem~\ref{thm:local} throughout,
using $\delta=1$ for $p=1$.
A polylogarithm in $N$ can use a constant multiplier.
We write $\Ot$ for suppression of polylogarithmic factors
in $N$ in the unit-cost model. All powers of logarithms are
fixed once $p$ and the failure exponent are fixed. Unless
specified otherwise, \emph{with high probability} allows failure
at most $N^{-c}$ for any fixed $c>0$ chosen in advance. We
can sum these bounds over polynomially many conditional calls
by increasing $c$. The proofs may
assume $N$ sufficiently large. For bounded $\tau$ and $p>1$,
solve repeatedly with the original capacities, opening closed
vertices of computed load at least $d_v/2$. Use gap at most
$\delta$ and load error at most $1/4$ per coordinate, available
by Theorem~\ref{thm:explicit} and Section~\ref{sec:accuracy}.
Each opening charges at least $d_v/4$ to the eventual truncated
load, so at most $4\tau$ volume opens. When no vertex qualifies,
the computed solution is feasible. If the whole graph opens,
solve it directly. Use the same final accuracy and sparse
recovery as in Lemma~\ref{lem:trim}.

\stitle{Minimum-cost flow.}
The common optimization tool for all exponents is the following
result on supplied graphs.

\begin{theorem}[{\cite[Theorem~7.1]{Wice}}]\label{thm:mcf}
On a directed multigraph of size $m$, with integral capacities,
costs and balances of magnitude at most $U$, an integral
minimum-cost flow and integral optimal prices can be obtained,
or infeasibility detected, in expected time
$m\log^{O(1)}(2+m+U)$.
\end{theorem}

Use the sign of prices for which the reduced cost of $vw$ is
$c_{vw}-x_v+x_w$. Feasibility and nonnegative residual costs
are checked on the input. Capping the time at a constant
multiple of the expected bound and repeating independently
gives any desired inverse-polynomial failure probability with
a logarithmic overhead. Every use of this theorem can scale
amounts and costs separately to integers.

\stitle{Optimization on an explicit graph.}
The following version is proved in Section~\ref{sec:explicit}.
It includes two special cases used repeatedly. The first is the
restricted problem. The second is sending prescribed supplies to
the closed set with \emph{zero} absorption on the open set.

\begin{theorem}[Explicit optimization]\label{thm:explicit}
Fix $p>1$. On a supplied graph of size $m$ counting vertices and edges,
let conductances be positive and let supplies and capacities be
nonnegative multiples of $1/D_0$, with $D_0$ a positive integer.
Each component has more capacity than supply. Let $U\ge2$ bound
$m,D_0$, all input magnitudes, reciprocal conductances and the
reciprocal requested gap. There is a Las Vegas algorithm returning
a feasible primal and a nonnegative dual with that gap in expected
$m\log^{O_p(1)} U$ work. Prices at vertices of capacity at least
one more than total supply can be set to zero. A verified result
can be obtained within the same form of bound with any fixed
inverse-polynomial failure probability in $U$.
\end{theorem}

We also use a grid form of the second case. For any $\eta>0$ choose
a sufficiently small dyadic grid step $\omega$ for both the given
supplies and all returned flows. We can achieve norm error at most
$\eta$ from the minimum-norm flow with $\log(1/\omega)$ polynomial
in the logarithms of the size, weight bounds, total supply bound
and $2+1/\eta$. The same grid can be used in all calls. See
Section~\ref{sec:repair}.

\stitle{Compression at terminals.}
The \emph{trace} of a graph on a terminal set $B_0$ is the function
\[
           \cE_{B_0}(z)=\min_{x|_{B_0}=z}\cE_w(x).
\]
Every comparison of traces used here holds for all terminal values
at once. A Steiner vertex means simply a free variable of the
minimization in the new graph.

\begin{theorem}[Coarse terminal graph]\label{thm:trace}
Fix $q>1$. Let a graph have size $m\le N^4$ and
$\log(2+w_e+1/w_e)=O(\log^a N)$ for a fixed $a$.
Given any terminals $B_0$ and $M\ge2$ bounded by any fixed power
of $\log N$, in $m\,\mathrm{poly}(M,\log N)$ time one can construct
a graph on $B_0$ and $O(m/M)$ free vertices. With high probability
its trace is within a factor $\LL=\log^{O_{q,a}(1)}N$ in both
directions of the input trace. Its edges are supplied with an
orientation of maximum outdegree $\LL$ and dyadic weights between
$N^{-O_q(1)}\min w$ and $N^{O_q(1)}\max w$. The powers in the
distortion and outdegree bounds are independent of the power
chosen for $M$.
\end{theorem}

Components are processed separately. A terminal alone requires
no edges. For a prescribed divergence $b$ supported on $B_0$
and summing to zero on each component,
the least possible flow norm equals
\[
           \sup_{\cE_{B_0}(z)\le1} b^\top z .
\]
This is norm duality applied to the incidence matrix, or follows
from H\"older and the equations of the minimum-norm flow. Thus
Theorem~\ref{thm:trace} allows a flow to be transferred in
\emph{either} direction with polylogarithmic loss, provided its
divergence vanishes on the eliminated rows. The comparison remains
true after attaching a common graph at the terminals, by adding
its nonnegative energy before minimizing. We use only the
existence of these flow transfers in the analysis.

The construction of Theorem~\ref{thm:trace} is given in
Sections~\ref{sec:game} and~\ref{sec:trace}. We give a direct
weighted counting argument for the distance scales we use.
The construction needs no minimum-cost flow calls.

\stitle{Where the time bound for minimum-cost flow enters.}
One can first count an exact integral minimum-cost flow call
at its input size, including its vertices. Section~\ref{sec:explicit}
shows that an explicit power-cost solve then costs
$m\log^{O_p(1)} U$, including all of its linear-cost calls.
Sections~\ref{sec:discovery} and~\ref{sec:recursion} bound this
work over all searches. Section~\ref{sec:transport} also uses the
linear-cost calls directly to assign supplies to the boundary.
In both algorithms the total input size to these calls is
$\Ot(\tau)$ in expectation and with high probability, and
$\log U=\log^{O_p(1)}N$ for every call. Thus
Theorem~\ref{thm:mcf} supplies exactly the final time bound.
The discovery argument and the query bound are independent
of the implementation of minimum-cost flow.
\section{Finding a region for the diffusion}\label{sec:discovery}

In this section $p>1$. The search uses auxiliary flows to choose which lists to open.
They need not approximate the final diffusion. Once the excess
is small we compute the actual diffusion by one restricted solve
and a feasible correction.

\subsection{What we need from a batch}

Give every closed vertex a counter, with threshold $d_v$. An
individual call to the search lasts one unit of time. Its inputs
are a supply $b$ on open vertices and a price $P>0$. Attach to each
$s\in\supp b$ a private vertex $\bar s$ that stays closed through
this call. Keep unit conductances on ordinary edges. The new edge
has conductance $w_{s\bar s}=b_s/P^{q-1}$, so sending $z$ through
it costs $P|z|^p/b_s^{p-1}$ in the $p$th power of the norm.
This allows a source with no cheap route to wait.

For each current open set $A$ define $F_A^b$ to minimize
$\|f\|_w$ subject to $(Bf)|_A=b|_A$. This problem has no absorption
on $A$. Its price $u$ is zero off $A$, with
$F_A^b=F_w(u)$. Truncation gives $u\ge0$. The exit vector
$r=b-BF_A^b$ is nonnegative, supported on closed vertices and
has mass $\|b\|_1$. We have
\begin{equation}\label{eq:private}
   \|F_A^b\|_w^p\le P\|b\|_1,\qquad 0\le u\le P,\qquad
   r_{\bar s}=b_s(u_s/P)^{q-1}\le b_s .
\end{equation}
Indeed one can send everything to the private vertices. At a
maximum above $P$ a source would send more than $b_s$ to its
private vertex, and a nonsource maximum propagates along edges.

\begin{proposition}[One unit of search]\label{prop:batch}
Suppose $\|b\|_1\le\tau$, the supplies are multiples of a
common inverse-polynomial dyadic unit, and $P,P^{-1}$ are
polynomially bounded in $N$. Assume that the initial open
volume and the total initial counter balances are at most
$\tau\log^{O(1)} N$, with all counters below threshold.
For any prescribed inverse-polylogarithmic $\varepsilon$ and
$0<\chi\le1$ a procedure with work $\Ot(\tau)$ has the following
guarantee with high probability. It assigns nonnegative credits
$Q$ of total mass $\|b\|_1$ to vertices closed at the time of
credit, including private vertices. It reports $Q_{\bar s}$
for every private vertex. Each ordinary credit $z$ adds $\chi z$
to its counter. A vertex opens at its threshold, allowing an
overrun of at most $\chi\LL_0$ in a simultaneous group of
credits, with $\LL_0$ polylogarithmic and independent of $\chi$.
There exist
a flow $G$ with $BG=b-Q$ and intermediate open sets $A_j$ of
the call such that
\begin{equation}\label{eq:criterion}
 \left\|G-\frac1K\sum_{j=0}^{K-1} F_{A_j}^b\right\|_w
                \le \varepsilon(P\|b\|_1)^{1/p}.
\end{equation}
Here $K$ is a polylogarithm. The procedure need not compute $G$.
\end{proposition}

We prove this in Section~\ref{sec:recursion}. To see why it
suffices, take an arbitrary test potential $V$. If $\bar r$
is the mean of the $K$ reference exits, then~\eqref{eq:criterion}
and H\"older give
\[
    |(Q-\bar r)^\top V|
         \le \varepsilon(P\|b\|_1)^{1/p}\cE_w(V)^{1/q}.
\]
We can therefore test the whole search against a potential
chosen \emph{after} the last opening. We will also use
$\|G\|_w\le(1+\varepsilon)(P\|b\|_1)^{1/p}$, which follows
from~\eqref{eq:private}.

\subsection{Two capacities and the stage algorithm}

Take $J=\lceil C_0\log N\rceil$ for a sufficiently large constant
depending on the required accuracy. In successive blocks increase
the capacities between consecutive values of
\[
        (1/2+j/(2J))d,\qquad j=0,\ldots,J .
\]
Within a block denote the lower and upper capacities by $d^-,d^+$.
The separation is inverse logarithmic even if we use many stages
inside a block.

Start with no open rows and keep all openings across blocks.
Let $H_i$ be the open set at the start of stage $i$ of a block,
with $k$ stages numbered from zero. Write $x_i,y_i$ for the
two restricted optimal prices on this set, at $d^-,d^+$ respectively.
Set
\[
 b_i^-=b_{d^-}(x_i),\quad b_i^+=b_{d^+}(y_i),\qquad
 \beta=\|b_0^-\|_1 .
\]
Then $x_i\ge y_i$, $b_i^-\ge b_i^+$ and both total excesses
decrease with $i$. We may assume that $\beta$ is at least a small
inverse polynomial, as specified at the end of this section.

Reset the counters at the start of each block. Put
$c_p=1-2^{1-q}>0$ and $\chi=100/(c_p k)$. We choose $k$ large
enough that $\chi\le1$ and $\chi$ times the overrun bound in
Proposition~\ref{prop:batch} is at most one. Fix a list of all
dyadic scales in a polynomial range, in \emph{increasing} order.
At stage $i$ do the following, using the lower-capacity solve only.
\begin{enumerate}
 \item Open every closed vertex with $a(x_i)_v\ge d_v^-/2$.
 In particular all excess sources are now open. Start with the
 available supply $b=b_i^-$.
 \item At scale $T$ apply Proposition~\ref{prop:batch} to $b$ with
 price $P=\theta T$ and counter multiplier $\chi$. Write
 $Q^T$ for its normalized credits. For the next scale replace
 each $b_s$ by
 \begin{equation}\label{eq:unspent}
                  \min\{b_s,Q^T_{\bar s}\}.
 \end{equation}
 Discard the private vertices but keep all openings and ordinary
 counters. Repeat until the list ends or no supply remains.
 \item Use the resulting set as $H_{i+1}$.
\end{enumerate}
If the whole graph opens, an explicit solve finishes the
computation. The quantities $\theta$ and $\varepsilon$ are
inverse polylogarithmic. Section~\ref{sec:accuracy} gives
the implementation of the opening test and the rounding down
of all new supplies. We allow small downward losses already
in the proof.

\stitle{Reading only a linear number of entries.}
The important feature of~\eqref{eq:unspent} is that each unit
of excess can be spent only once in a stage, even if we try
many prices. Write $b^T$ for the input at scale $T$ and
\[
             z_{T,s}=(b^T_s-Q^T_{\bar s})_+ .
\]
Use zero for absent entries and skipped calls. The total ordinary
credit before applying $\chi$ is
$\sum_s(b^T_s-Q^T_{\bar s})\le\sum_s z_{T,s}$.
Every $z_{T,s}$ decreases the available supply by at least that
amount. Thus all ordinary counters together receive at most
$\chi\beta$ in a stage, or $100\beta/c_p$ in a block.

The direct opening test in step 1 costs volume $O(\tau)$ even
summed over all blocks. For this accounting compare with the restricted solution
on the current rows at the \emph{fixed} capacity $d/2$.
On a closed vertex its load is at least the load used in the test,
by price monotonicity. Its truncated load therefore pays at
least $d_v/4$ there, and these truncated loads only increase
across all openings. Use the last proper open set if the final
step opens the graph. The sum of the charges is at most $\tau$.

Even the crude bound $\beta\le\tau$ in all $J$ blocks therefore
gives size $\Ot(\tau)$ for the known graph. Since prices vanish
on the exterior and currents have magnitude at most $\tau$,
the restricted prices are polynomially bounded in $N$. The next
lemma makes the successive values of $\beta$ decrease geometrically,
since the higher capacity of one block is the lower capacity of
the next. Thus the total opened volume is in fact $O_p(\tau)$.

\begin{lemma}[Block progress]\label{lem:block}
With suitable polylogarithmic parameters, if the calls satisfy
Proposition~\ref{prop:batch} then
$\|b_k^+\|_1\le 0.9\beta$.
\end{lemma}

The argument uses the following sequence of implications.
If most excess survives, most stages have many sources whose
one-stage price increase is small compared with their final
price. At such a source there should be a cheap way to
reach the new boundary. We prove this with the two capacities,
then use the final price to show where the search credits
must go. Before the block can end, those credits would have
paid for more useful rows than exist.

We prove the lemma assuming the contrary throughout the block,
so that for every $i$
\begin{equation}\label{eq:contrary}
        0.9\beta<\|b_i^+\|_1\le\|b_i^-\|_1\le\beta .
\end{equation}
We first show that at most stages many excess sources gain only
a small part of their final price. We then use the two capacities
to locate the destinations that the calls must reach.

\subsection{How often can a price jump?}

Use the high-capacity solutions only. Write $f_i=F(y_i)$,
$b_i=b_i^+$ and
\[
 Z_i=y_k-y_i,\qquad D_i=y_{i+1}-y_i,\qquad
 a'_i=\min(a(y_i),d^+),\quad p_i=a'_{i+1}-a'_i .
\]
The vector $Z_i$ is the price still to be gained by the end
of the block. We have $0\le D_i\le Z_i$, $p_i\ge0$ and
\begin{equation}\label{eq:increment}
 B(f_{i+1}-f_i)=b_i-b_{i+1}-p_i,\qquad
            \sum_{i<k}\|p_i\|_1\le\beta.
\end{equation}
Let $\zeta$ be a small inverse polynomial, $l(t)=\log(1+t/\zeta)$,
$L=1+l(\|y_k\|_\infty)$, and $M_e(z)=\max(z_v,z_w)$ on $e=vw$.

\begin{lemma}[Weighted changes]\label{lem:changes}
For $R=\max(2,p)$ and every $0<\lambda<1$,
\begin{align}
 \sum_{i<k}\sum_e
 \frac{S_h(\partial_e y_{i+1},\partial_e y_i)}
      {\zeta+M_e(Z_i)}&\lesssim_p \beta L,\label{eq:change}\\
 \sum_{i<k} b_i^\top \frac{D_i}{\zeta+Z_i}
 &\le\beta+O_p\big(\beta L(k\lambda+\lambda^{1-R})\big).
                                                        \label{eq:jump}
\end{align}
Ratios of vectors are coordinatewise.
\end{lemma}

\begin{proof}
Let $m_{ie}$ be the divided difference of $l$ at the two endpoint
values of $Z_i$, using the derivative at equality. This is the
average of $l'$ along the segment joining the values. Thus
$m_{ie}\ge1/(\zeta+M_e(Z_i))$ and $m_{i+1,e}\ge m_{ie}$.
For each edge set $z=\partial_e y_k$ and
\[
 U_e(s)=h(z-s)-h(z)+h'(z)s,\qquad
 g_{ie}=f_{k,e}-f_{i,e}=U_e'(\partial_e Z_i).
\]
Both $U_e$ and its convex conjugate $U_e^*$ are nonnegative
and vanish at zero. The tangent identity gives
\begin{align*}
 (g_{ie}-g_{i+1,e})\partial_e Z_i
 &=U_e^*(g_{ie})-U_e^*(g_{i+1,e})
                        +D_{U_e^*}(g_{i+1,e},g_{ie}),\\
 D_{U_e^*}(g_{i+1,e},g_{ie})
 &=D_h(\partial_e y_i,\partial_e y_{i+1}).
\end{align*}
Multiply by $m_{ie}$ and sum. With
$R_i=\sum_e m_{ie}U_e^*(g_{ie})$, the increasing weights give
\begin{align*}
 b_i^\top l(Z_i)-b_{i+1}^\top l(Z_{i+1})
 &\ge(f_{i+1}-f_i)^\top\partial l(Z_i)\\
 &\ge R_i-R_{i+1}
              +\sum_e m_{ie}D_h(\partial_e y_i,\partial_e y_{i+1}).
\end{align*}
We used~\eqref{eq:increment} and $Z_i=Z_{i+1}$ on the closed
vertices supporting $b_{i+1}$. Since $R_k=0$, summing proves
\eqref{eq:change} by~\eqref{eq:bregman-power}. Testing
$B(f_k-f_i)\le b_i$ directly by $l(Z_i)$ gives also
\begin{equation}\label{eq:fullchange}
 \sum_e\frac{S_h(\partial_e y_k,\partial_e y_i)}
                  {\zeta+M_e(Z_i)}\le\beta L.
\end{equation}

For $a,w\ge0$ let $\ell_a(w)=w(a+w)^{p-2}$ and
$\rho_a(w)=w\ell_a(w)$, with value zero at the origin.
By~\eqref{eq:bregman-power} for exponent $p$, on an edge of
initial current magnitude $a$ a change of current of magnitude
$w$ changes the drop by $\asymp_p\ell_a(w)$ in absolute value.
Moreover
\[
        w\ell_a(v)\le\lambda\rho_a(v)+\lambda^{1-R}\rho_a(w).
\]
Split at $w=\lambda v$ and use
$\ell_a(w/\lambda)\le\lambda^{1-R}\ell_a(w)$.

Test~\eqref{eq:increment} by $\phi=D_i/(\zeta+Z_i)$.
It is in $[0,1]$ and vanishes on the support of $b_{i+1}$.
Writing the quotient difference with the larger denominator gives
$|\partial_e\phi|\le (|\partial_e D_i|+|\partial_e Z_i|)/
(\zeta+M_e(Z_i))$. The first numerator times the magnitude of
the flow change is the symmetric error in~\eqref{eq:change}.
For the second use the last product inequality with
$a=|f_{i,e}|$, $w=|f_{i+1,e}-f_{i,e}|$ and $v=|f_{k,e}-f_{i,e}|$.
Equations~\eqref{eq:change} and~\eqref{eq:fullchange} give
\eqref{eq:jump}.
\end{proof}

Fix an inverse-polylogarithmic $\alpha>0$. For $\lambda$ sufficiently
small compared with $\alpha/L$ and $k$ a sufficiently large
polylogarithm, at least half the stages have
\begin{equation}\label{eq:good}
  \sum_{s:\ D_i(s)>\alpha(\zeta+y_k(s))\
            \text{ or }y_k(s)<z_0} b_i^+(s)\le\beta/20 ,
\end{equation}
where $z_0$ is a sufficiently small inverse polynomial and
$\zeta\le\alpha^2 z_0/4$. Indeed $Z_i(s)=y_k(s)$ on these
sources. For the small prices, each excess source opens, so the
increase of its net outflow is at least $b_i^+(s)$. Increasing
its price alone by $z_0$ bounds this increase from above by
$d_s\,\mathrm{poly}(N)z_0^{\min(1,q-1)}$, by the power law and
monotonicity of the other prices. The sum of these degrees is
$O(\tau)$ per stage. The rest follows from~\eqref{eq:jump}.
Call a stage satisfying~\eqref{eq:good} good.

\subsection{What the two capacities buy}

Let $\ell=1+\eta$ with $0<\eta=\Theta_p(1/J)\le1/4$ chosen so that
$c=\ell^{q-1}\le1.01$ and $c d^-\le d^+$. Put $r=1+\eta/2$.
For $j\ge i$ use $x=x_i$, $y=y_j$. For $1\le t\le\ell$ write
\[
        U_t=y-tx,\qquad g_t=F(y)-t^{q-1}F(x).
\]
On $\{U_t>0\}$ we have $a(y)=d^+$, so
\begin{equation}\label{eq:cross}
  Bg_t=(1-t^{q-1})\Delta+t^{q-1}a(x)-d^+
        \le t^{q-1}\big(b_i^--(d^--a(x))_+\big).
\end{equation}
Drops of $U_t$ and currents $g_t$ have the same sign. Summing
over this set therefore gives
\begin{equation}\label{eq:budget}
       \sum_{v:\,y_v>t x_v}(d_v^--a(x)_v)_+\le\beta .
\end{equation}
Take $i=0$, $j=k$ and put $T_*=\supp y_k$. Any ordinary vertex
credited in the block was closed initially and escaped the first
preopening step, so $d_v^--a(x_0)_v\ge d_v/4$. A credited vertex
of $T_*$ therefore belongs to the set in~\eqref{eq:budget}
at $t=1$. Its counter receives at most $d_v+1\le2d_v$ including
any overrun. Thus the total added to counters in $T_*$ over
the entire block is at most $8\beta$.

For one comparison the fields $g_t$ may be very small on edges
with large old drops. Use two comparisons by setting
\[
  A_e=\sum_{t\in\{1,r\}} |g_{t,e}|\,
                  |\partial_e l((U_t)_+)|,\qquad
  m_e=\max(|\partial_e x|,|\partial_e y|).
\]
Testing~\eqref{eq:cross} by $l((U_t)_+)$ gives
$\sum_e A_e\lesssim_p L\beta$. At one of $t=1,r$ the difference
$|\partial_e U_t|$ is $\Omega(\eta m_e)$, by subtracting the two
drops. For this $t$ we have
$|g_{t,e}|\gtrsim_p\eta m_e^{q-1}$ by~\eqref{eq:bregman-power}.
At an endpoint $v$ with $y_v\ge\ell x_v$ both $U_1(v)$ and
$U_r(v)$ are at least a constant times $\eta y_v$. Therefore
\begin{equation}\label{eq:strip}
  A_e\gtrsim_p
  \eta^2 m_e^{q-1}\frac{\min(m_e,y_v)}{\zeta+y_v}.
\end{equation}
In fact an increasing step in $U_t$ has logarithmic variation at
least a constant times $\min(1,\eta m_e/(\zeta+y_v))$, and a
decreasing step leaves variation of at least
$\Omega(\eta\min(m_e,y_v)/(\zeta+y_v))$ after clipping.

We use~\eqref{eq:strip} in two ways. First, on edges with
\emph{both} endpoints in $\{y\ge\ell x\}$, take $v$ with the
larger $y$ and note $m_e\le y_v$. This gives
\begin{equation}\label{eq:strip-energy}
 \sum_{e\ \mathrm{inside}\ \{y\ge\ell x\}}
             \frac{m_e^q}{\zeta+M_e(y)}
                  \lesssim_p \eta^{-2}L\beta .
\end{equation}
Second, take $j=k$ and $T\ge4\zeta$. Use the test potential
\begin{equation}\label{eq:V}
 V_v=\min\big((y_v-\zeta)_+,T\big)(1-\ell x_v/y_v)_+,
\end{equation}
interpreted as zero at $y_v=0$. It vanishes off $T_*$ and lies
in $[0,T]$. We have
\begin{equation}\label{eq:V-energy}
                     \sum_e|\partial_e V|^q
                              \lesssim_p\eta^{-2}L T\beta .
\end{equation}
To see this, on a nonconstant edge take $v$ with larger $V$,
so $S=y_v>\zeta$ and $y_v>\ell x_v$. Then
$|\partial_e V|\lesssim_p\min(S,T)\min(m_e/S,1)$.
For $m_e\ge S/2$ use the bound at $v$. Otherwise the $y$ values
are comparable, the ratio factor changes by $O(m_e/S)$, and
the first factor is constant if $S>4T$. Now
$\min(S,T)^q\le T S^{q-1}$, so~\eqref{eq:strip} gives the result.

\subsection{A cheap flow to the end of a stage}

\begin{lemma}\label{lem:cheap}
At a good stage there are flows $f^T$ from supplies $b_T'$ to
vertices outside $H_{i+1}$, one for each scale, with
\[
 \begin{gathered}
 \sum_T b_T'\le b_i^-,\qquad
 \sum_T\|b_T'\|_1\ge 2\beta/3,\qquad
 \supp b_T'\subseteq\{s:T\le y_k(s)<2T\},\\
                   \sum_e |f^T_e|^p\le\LL_1\alpha T\beta .
 \end{gathered}
\]
Here $\LL_1$ is polylogarithmic. The flows are acyclic and the
algorithm need not find them.
\end{lemma}
\begin{proof}
Take $x=x_i,y=y_{i+1}$. Direct $g_\ell$ down $U_\ell$ inside
$\{U_\ell>0\}$ and keep its edges leaving this set, stopping at
the first vertex outside. Sources there are bounded by $c b_i^-$
by~\eqref{eq:cross}. For $v\in\supp b_{i+1}^+$ we have
$x_v=y_v=0$ and $a(x)_v\le d_v^-$, since $v$ is still closed.
Thus
\[
       -(Bg_\ell)_v\ge a(y)_v-c a(x)_v\ge b_{i+1}^+(v).
\]
Every edge bringing positive $g_\ell$ to $v$ comes from the
positive set of $U_\ell$. Decompose this acyclic flow into paths,
keep exactly $b_{i+1}^+$ at these sinks and divide the retained
flows by $c$. The resulting source is at most $b_i^-$, of mass
at least $0.9\beta/c$. Each retained edge has both ends in
$\{y\ge\ell x\}$. On a source $s$ we have $x_i(s)=y_i(s)=0$,
so its initial $U_\ell$ is $D_i(s)$.

By~\eqref{eq:contrary}, the mass of $b_i^--b_i^+$ is at most
$\beta/10$. Discard the exceptional sources of~\eqref{eq:good}.
This loses at most $3\beta/20$ in all. Split the paths by their
source class $T\le y_k(s)<2T$, using the scale list with first
value between $z_0/2$ and $z_0$ and last value at least the
polynomial price bound. Write $l_0=O_p(\log N)$ for the list
size and $\gamma=1/(100l_0)$. Consider one class.
We have $\zeta\le\alpha T$. Each path in the class starts at
$U_\ell(s)\le D=4\alpha T$ and ends at zero.

We must still bound the \emph{unshifted} cost of these paths.
A path low in $U_\ell$ could pass through very large values
of $y$. Write $t_e$ for the total traffic of the selected paths.
It satisfies
\[
  \sum_e t_e|\partial_e U_\ell|\le D\beta,\qquad
  t_e\le |g_{\ell,e}|\lesssim_p m_e^{q-2}|\partial_e U_\ell|.
\]
With zero terms omitted, Cauchy--Schwarz and
\eqref{eq:strip-energy} give
\[
 \sum_e t_e\frac{|\partial_e y|}{\sqrt{\zeta+M_e(y)}}
   \lesssim_p
    \left(\sum_e t_e|\partial_e U_\ell|
      \sum_{e:t_e>0}\frac{m_e^q}{\zeta+M_e(y)}\right)^{1/2}
   \lesssim_p \eta^{-1}\sqrt{LD}\,\beta .
\]
The variation on a path reaching $y\ge A D$ is at least
$\sqrt{\zeta+A D}-\sqrt\zeta$ by its descent back to $y=0$.
For $A=C_p\eta^{-2}L/\gamma^2$ with $C_p$ sufficiently large
we may discard all such paths and lose at most $\gamma\beta$. On the remaining
paths $M_e(y)\le A D$. Use $|g_{\ell,e}|^p\lesssim_p m_e^q$
and~\eqref{eq:strip-energy} once more. This proves the claim
for each remaining flow $f^T$, with
$\LL_1=O_p(\eta^{-4}L^2/\gamma^2)$. The total remaining mass is
at least $(0.9/c-3/20-l_0\gamma)\beta\ge2\beta/3$.
\end{proof}

\subsection{Paying for useful vertices}

\begin{proof}[Proof of Lemma~\ref{lem:block}]
At a good stage take the flows of Lemma~\ref{lem:cheap}.
A source in class $T$ may have spent part of its supply
\emph{before} the call at $T$. This is helpful since every
earlier call had a smaller price. We make this point precise.

\stitle{How much leaves the private exits?}
Let $C_T=\{s:T\le y_k(s)<2T\}$ and
$e_T=\min(b_T',b^T)$ coordinatewise. Restrict the paths of
$f^T$ to start with $e_T$, obtaining a flow $f'$ of no
greater cost. In the call at $T$ all reference sets $A_j$
are contained in $H_{i+1}$. For each reference price $u$
the destinations of $f'$ are closed. By H\"older and
\eqref{eq:private},
\[
 e_T^\top u=(f')^\top\partial u
       \le(\LL_1\alpha T\beta)^{1/p}(P\beta)^{1/q}
       \le\gamma P\beta,\qquad P=\theta T,
\]
where the last inequality follows by taking
$\LL_1\alpha/\theta\le\gamma^p$. At most $2\gamma\beta$ of
$e_T$ starts at $u_s>P/2$. Every other source sends at most
$2^{1-q} b_s^T$ to its private exit. In particular, writing
$\bar r$ for the average reference exits,
\[
 \sum_{s\in C_T}(b_s^T-\bar r_{\bar s})
       \ge c_p(\|e_T\|_1-2\gamma\beta),\qquad
                    b_s^T-\bar r_{\bar s}\ge0\quad\text{for all }s .
\]
On the private edges~\eqref{eq:criterion} and weighted
H\"older give
\[
 \sum_s|Q^T_{\bar s}-\bar r_{\bar s}|
 \le \left(\sum_s b^T_s/P^{q-1}\right)^{1/q}
                  \varepsilon(P\|b^T\|_1)^{1/p}
 \le\varepsilon\beta .
\]
Consequently $\sum_{s\in C_T}z_{T,s}$ satisfies the same lower
bound up to $\varepsilon\beta$, and
$\sum_s(Q^T_{\bar s}-b^T_s)_+\le\varepsilon\beta$.

For $s\in C_T$, the difference $b_T'(s)-e_T(s)$ is at most
the sum of all earlier spends $z_{R,s}$, $R<T$, plus any
downward rounding losses at $s$. Each source belongs to at
most one class. Suppose the combined losses over the entire
stage are at most $\beta/100$. Taking $\varepsilon\le c_p\gamma$
and summing over $T$ gives
\begin{equation}\label{eq:spend}
 \sum_T\sum_{s:\ y_k(s)\ge T} z_{T,s}
 \ge c_p\left(\sum_T\|b'_T\|_1-\beta/100-2l_0\gamma\beta\right)
                         -l_0\varepsilon\beta
 \ge c_p\beta/2.
\end{equation}
Indeed each earlier spend used here has $y_k(s)\ge T>R$,
and it is counted only once.

\stitle{Where does it arrive?}
Use $V$ from~\eqref{eq:V} with $x=x_i,y=y_k$, and give each
private vertex its source's value. On every excess source with
$y_k(s)\ge T$ we have $x_i(s)=0$ and $V_s\ge T/2$.
Test $BG=b^T-Q^T$ by $V$. Since $V$ vanishes off $T_*$
on ordinary vertices,~\eqref{eq:V-energy} yields
\[
 \begin{split}
 T Q^T_{\rm ordinary}(T_*)\ \ge\
 &\frac T2\sum_{s:\ y_k(s)\ge T} z_{T,s}
       -T\varepsilon\beta\\
 &-(1+\varepsilon)(P\beta)^{1/p}
                         (C_p\eta^{-2}LT\beta)^{1/q}.
 \end{split}
\]
The error in the first line pays for any private exit receiving
more than its own supply. Take $\theta$ small enough for the
last term to be at most $c_p\gamma T\beta$.
Divide by $T$ and sum. By~\eqref{eq:spend} a good stage
adds at least $\chi c_p\beta/5$ to the ordinary counters in
$T_*$. At least $k/2$ stages are good. This gives at least
$10\beta$, contradicting the budget $8\beta$
from~\eqref{eq:budget}.
\end{proof}

\stitle{Order of choices.}
Use an a priori $O_p(\log N)$ upper bound for $L$ from the
size bound and set $\gamma=1/(100l_0)$. For example choose
\[
 \varepsilon\asymp_p\gamma,\qquad
 \theta\asymp_p\gamma^p(\eta^2/L)^{p-1},\qquad
 \alpha\asymp_p\gamma^p\theta/\LL_1,\qquad
 \lambda\asymp_p\alpha/L
\]
with sufficiently small constants in order. The unscaled overrun
bound of the batch algorithm is independent of $k$. Take $k$
a sufficiently large constant times the sum of that bound and
$1+L\lambda^{1-R}/\alpha$. The separation between the two
capacities depends on the number of blocks only. It does not
decrease when we increase $k$.

\subsection{Accuracy and completion}\label{sec:accuracy}

We give the details to distinguish exact reference flows in the
proof from actual computed supplies. In any restricted solve take
a feasible primal with sufficiently small inverse-polynomial gap
against a dual point zero on the closed vertices. Theorem~\ref{thm:explicit}
applies, since the capacities are rational with a common denominator
$2J$ and the exterior capacities are replaced by $\tau+1$.
Equation~\eqref{eq:gap} against the true dual and
\eqref{eq:bregman-power} for exponent $p$ show that we can obtain
$\|\widetilde a-a(x)\|_1\le\nu$ for any inverse-polynomial $\nu$.
Indeed the sum of the $D_{|\cdot|^p/p}$ errors bounds the
$p$th power of each flow error for $p\ge2$ and its square up to
a polynomial factor for $p<2$. Use conservation and the size
bound. The computed cost itself bounds the computed currents
polynomially.

Open a closed row at $\widetilde a_v\ge d_v^-/2-\nu$. This
includes every required opening and loses at most $2\nu$ in its
volume charge. Round $(\widetilde a_v-d_v^--\nu)_+$ down on a
dyadic grid of step comparable to $\nu$ for the input $b$.
It is a subvector of $b_i^-$, differing in total by at most
$O(\tau\nu)$, since the volume of its possible sources is
$O(\tau)$. Round~\eqref{eq:unspent} down on this grid as well.
The total loss $O(l_0\tau\nu)$ is at most $\beta/100$ for
sufficiently small $\nu$, as used in~\eqref{eq:spend}. The
positive supplies are now at least inverse polynomial. Their grid
can be refined inside Proposition~\ref{prop:batch}. For $\nu$
small enough the actual preopening threshold still charges at
least $d_v/5$ to the fixed-capacity comparison. The budget
$8\beta$ uses only vertices which escaped the test, so it does
not change.

We will stop at a sufficiently small inverse-polynomial
target $e_0$ for the exterior excess. We first explain how to finish
on that event, including how to keep the flow sparse.

\begin{lemma}[Sparse recovery]\label{lem:trim}
Suppose that at the original capacities we have computed a
restricted primal and dual $(f,a,x)$ of gap $\xi$ with $x=0$
on closed vertices. Suppose its total overflow is at most $e_0$.
For sufficiently small inverse polynomials $\xi,e_0$ we can
obtain all conclusions of Theorem~\ref{thm:local} in linear work
on the known graph, apart from dictionary costs.
\end{lemma}
\begin{proof}
Take a small inverse polynomial $t>\xi$ and put $T=\{x>t\}$.
The vertex terms in~\eqref{eq:gap} give
\[
       \vol(T)\le\sum_{v\in T}a_v+\xi/t<\tau+1 .
\]
Thus $\vol(T)\le\tau$ by integrality. Replace $x$ by $(x-t)_+$.
The energy cannot increase and the dual value decreases by at
most $\tau t$. Both potentials vanish on every closed vertex.

Keep exactly the edges incident to $T$ and set the other flows
to zero. On an omitted edge $|\partial_e x|\le t$, so its
nonnegative individual gap term implies
\[
             |f_e|^p/p-t|f_e|\le\xi,\qquad
             |f_e|\le(2pt)^{1/(p-1)}+(2p\xi)^{1/p}.
\]
Denote the sum of omitted magnitudes by $r$. The remaining
graph uses at most $\tau$ edges. Include all sources even if
isolated. Recompute the absorptions by conservation. The total
distance outside the intervals $[0,d_v]$ is at most
$e_0+2r=:e$, which we make less than one. In each component
the total absorption equals its integer supply, so it cannot
exceed its integer capacity. By Lemma~\ref{lem:forest} we can
restore feasibility by changing each kept edge by at most $e$.
The final vertex set has size at most $3\tau$.

The old magnitudes are bounded by a polynomial in $N$, by the
restricted gap and the acyclic optimal flow. Thus the cost
increase is at most $\tau\,\mathrm{poly}_p(N)e$. With at most
$N^3$ known edges, first choose $t$ small enough, then $\xi$
and $e_0$, so that $\xi+\tau t+\tau\,\mathrm{poly}_p(N)e\le\delta$.
All three can be inverse polynomial in $N$ since $p$ is fixed.
The same argument applies if every row has opened, with zero
overflow.
\end{proof}

Stop the search early at any start of a block with computed
lower-capacity excess at most $e_0/2$ and solve at the original
capacity on the same rows. Take $\nu\ll e_0$ so this suffices
for the preceding repair and every other block has
$\beta\ge e_0/4$. Otherwise Lemma~\ref{lem:block} over $J$
blocks reduces the original-capacity excess below $e_0/4$,
as $N(0.9)^J\le e_0/4$. At the last solve require both the gap
of Lemma~\ref{lem:trim} and the load accuracy $\nu$. One can fix
the parameters by first using $N^3$ as a size bound and choosing
$t,\xi,e_0,J,\nu,z_0,\zeta$ in this order, with $\zeta$ small
enough for any of the inverse polylogarithms used above.
The search fits the size bound for sufficiently large $N$.

\stitle{An unconditional query bound.}
Before reading any list enforce the $O_p(\tau)$ volume bound,
using for example $(6+1000/c_p)\tau$. Only sources and vertices
met in these lists need degree queries. Verify that all flow edges are known and that all positive
prices are on open rows. Check the support bounds, feasibility
and gap on the known graph, including every source and endpoint
of a flow edge. All other vertices and edges contribute zero
under zero extension. Cap the work and fall
back on timeout, on reaching the volume cap prematurely or
on failure of verification. The high-probability guarantees
can use any fixed exponent in $N$. A union bound makes the
probability of fallback at most $N^{-A-3}$ for any fixed $A>0$.

The fallback starts from scratch with the original capacities.
Use the repeated restricted solves described before
Theorem~\ref{thm:explicit}, with verified accuracy at every
solve. This reads volume at most $4\tau$ and costs
$\Ot(\tau^2)$ in expectation, including at most $4\tau+1$
verified solves and sparse recovery. No failure of an explicit
solve costs any further input queries. Thus every run uses
$O_p(\tau)$ queries, expected work is $\Ot(\tau)$, and the
same work bound holds with probability at least $1-N^{-A}$.
The dictionaries need only $O(\log N)$ label comparisons per
operation. This proves Theorem~\ref{thm:local} for $p>1$ once
Proposition~\ref{prop:batch} is proved.
\section{Charging the boundary in nearly linear time}\label{sec:recursion}

Here we prove Proposition~\ref{prop:batch}. In one search the
private vertices and ordinary graph are fixed. There is a natural
but expensive rule. At every instant compute the minimum-norm flow
to the current closed set, and use the exit amounts as rates on
the closed vertices. Recomputing after each opening is precisely
the cost we want to avoid.

We use a tree of time intervals. An interval starts with an exposed
graph and a nonnegative supply vector $b$, which may now have mass
also at closed vertices. A call uses its own fixed graph and supply
throughout its interval. Its active vertices are those currently
open in this graph. The graph need only be stored on edges incident
to an active vertex. The remaining edges, called dormant, can be
left with the caller. A dormant edge becomes exposed at the first
opening of either endpoint. Previously exposed edges are never
queried again in the input graph.

\subsection{Passing the exit amounts to a smaller graph}

Let $K$ be a sufficiently large power of two of polylogarithmic
size. A unit interval has $K$ children of equal length, recursively
to the first depth $h_0$ for which
$K^{h_0}\ge\max(2,\tau)$. Thus a bottom interval has direct credit
at most one. Write $A$ for the active set in a call. Let $F_A^b$
be the minimum-norm flow with $(BF_A^b)|_A=b|_A$ in its graph,
and write $r_A=b-BF_A^b$. Omit the call on zero supply, for
which zero credits and zero flow suffice. A closed supply contributes its
entire amount at its own vertex in addition to any incoming flow.
All rates add to $\|b\|_1$, the same in every descendant.

At a bottom interval compute this flow at entry. For its duration
$t$ credit $t r_A$ in one group, then process all openings.
For ordinary vertices multiply the counter increments by $\chi$.
Keep all gate and private balances in unscaled units. At
an internal interval do the following for $j=0,\ldots,K-1$.
\begin{enumerate}
\item With the current active set $A_j$, compute
      $f_j=F_{A_j}^b$ and $r_j=b-Bf_j$.
\item Apply Theorem~\ref{thm:trace} to the exposed graph, taking
      its closed vertices as terminals. Discard the old active
      rows for this child. Give every new free vertex a fresh
      name, even if it copies an old row. Make these vertices active and
      keep the original dormant edges attached to the terminals.
      Modify the resulting graph by the star replacements below.
\item Run the child with supply $r_j$ at the same rate for $1/K$
      of the parent's duration. Restore the parent graph and
      its supply, retaining the openings of its vertices and
      all edges revealed at them. Use $A_{j+1}$ for the resulting
      active set. In particular the next child starts from a
      fresh solve for the enlarged open set in the parent.
      Only the openings and counter balances carry over from
      the previous child.
\end{enumerate}
A child can be supplied on a large set of closed vertices.
Only changes to these supplies need to be passed explicitly.
In particular a closed vertex left isolated by elimination
retains its entire rate. Its rate can be positive even when
the compressed graph has no edges. The flow computation uses
the exposed graph alone. In each
connected component of this graph meeting an active row there
is a closed vertex. Indeed the full graph has a permanently closed
vertex in every component, and the trace comparison preserves
connectivity between terminals by its zero-energy vectors. We
drop free components meeting no terminals.

\subsection{A star with many closed leaves}

The number of free vertices in the compressed graph is small.
The number of edges from them to closed vertices need not be.
There is a similar difficulty if a single closed vertex acquires
a long list of new edges. We describe a replacement that permits
these lists to be read gradually.

Use the orientation from Theorem~\ref{thm:trace}. Edges whose tail
is a new free vertex are already exposed, at most $\LL$ per such
vertex. For the other edges group incoming edges at each head $v$
by their weight $w$. There are polylogarithmically many weights.
Each group consists of leaves $u$ which are closed at creation.
Count occurrences if an edge is repeated. Leave a group of
size at most $D$ unchanged, where $D$ is a polylogarithm fixed
below. Replace a larger group of size $d$ by
\[
             v\ \xleftrightarrow{\ dw\ }\ g\
                         \xleftrightarrow{\ w\ }\ u
                   \quad\text{for every leaf occurrence }u .
\]
The edge $vg$ occurs once. The new vertex $g$, called a gate,
is closed and has zero initial supply. Its lifetime is the
child interval. All edges of the replacement belong to the
graph from creation, even if both endpoints are still closed.

\stitle{When to open a gate.}
A gate holds any credits reaching it. Open it when its credits
reach $d$ or when at least half its leaf occurrences have opened.
On opening, distribute the held credits uniformly over the leaf
occurrences that were closed just before this group of openings.
A gate still closed at the end of its interval distributes its
balance the same way and disappears. At least half of the
occurrences are available for each such distribution. The leaves
can be ordinary vertices, private vertices or gates of ancestors.
A gate never pays its center. Paying the center could put
the entire balance on one vertex in a single step. By paying
the leaves we bound the overrun independently of the degree
of the center.

Here are details of simultaneous crossings. A closed vertex can
be a leaf in at most $\Gamma=O(\LL(1+h_0))$ occurrences in the
live graphs, by the orientation bound. Use an upper bound on
$h_0$ of $O(\log N)$ and take $D>100(1+\Gamma)$. After a group
of direct credits, mark the ordinary vertices and gates whose
counters have reached their thresholds. Close the set of marks
under the half-of-leaves rule, counting marked vertices as open.
For an expiry also mark the expiring gates for distribution.
Use the available leaves from just before this group. Send the
balances in decreasing order of creation depth, so a marked
gate receives all new amounts from younger gates before sending
its own. Apply the openings. Repeat on any new crossings, with
no new direct credit. At an expiry the graph being discarded
need not expose any further edges of its own. An expiring gate
with an unpaid threshold sends its balance even if it never opened.

A distribution can cause a new crossing late in a group.
We claim that every gate sends at most four per available
occurrence. Induct first over groups and, within a group, from
younger to older gates. A counter that crossed late in the
preceding group was below threshold before receiving at most
$4\Gamma$ there. It is marked now. Every other live counter was
below threshold before the current direct credit of at most
one. Thus a marked gate can hold at most $d+1+8\Gamma$ including
all payments in the present group. Dividing by at least $d/2$
proves the claim. At an ordinary vertex the overrun is at
most $\chi(1+8\Gamma)$, so we may use $\LL_0=1+8\Gamma$.
The private vertices never cause openings. Their total
credits are read at the end of the root interval.
Process expiries one depth at a time, starting at the deepest
and completing all induced crossings before the next expiry.
Each nonempty repetition opens a vertex or retires a gate.

\stitle{What a call counts.}
Divide the credits over a call by its duration and denote the
result by $Q$. For this accounting, follow a unit through the
gates created \emph{below} the call until it first reaches a
vertex of the call's graph. Stop there even if that vertex
is itself a gate of an earlier level. All younger gates start
empty and have paid out by the return. If a gate belonging to an ancestor already held credits when
this call began, its later distribution does not count a second
time in this call. No older gate can pay a younger one.
The parent's $Q$ is therefore the average of the child measures
after distributing the credits of the gates created for each
child. This convention
also covers a payment to a vertex marked for opening in the same
group. It was closed at the time of the payment.

\subsection{Why coarse compression suffices}

Consider one transition to a child. A flow on the parent graph
with zero divergence on the discarded rows can be transferred
to the child with a polylogarithmic factor in norm, keeping
its divergence at the terminals and giving zero divergence to
new vertices. Before the star replacements this follows from
Theorem~\ref{thm:trace} and the common dormant graph. For a star,
keep all the leaf currents and send their signed sum down the common
edge. H\"older bounds its $p$th power cost by the sum of the leaf
costs. For the reverse transfer at zero gate divergence simply
keep the leaf currents on the original edges.

In the reverse transfer the flow may instead have a net sink
amount $a$ at a gate, since the gate had no initial supply.
Distribute this amount according to the recorded payment.
The added cost in the $p$th power of the norm is at most
\[
             2^{p-1}(dw)^{1-p}a^p.
\]
By H\"older this is at most a constant times the cost on the
gate's incident edges, of total conductance $2dw$. Distinct
gates created in this transition use disjoint edge sets.
Adding these payments, using the triangle inequality and applying
the reverse transfer gives a polylogarithmic norm loss. Write
$S$ for a uniform bound on the \emph{product} of the two transfer
factors. All comparisons hold with high probability simultaneously
for the live constructions. None depend on which closed vertices
open later.

\begin{lemma}[Successive reference flows]\label{lem:sumflow}
Within an interval let $f_K=F_{A_K}^b$ at return. For $R=\max(2,p)$,
\[
       \sum_{j<K}\|f_{j+1}-f_j\|_w^R\lesssim_p\|f_K\|_w^R.
\]
\end{lemma}
\begin{proof}
The affine constraints grow with the active set. Thus the norms
increase, and the derivative of $J(f)=\|f\|_w^p/p$ at $f_j$
pairs to zero with $f_{j+1}-f_j$. Consequently
\[
     \sum_{j<K}D_J(f_{j+1},f_j)=J(f_K)-J(f_0).
\]
For $p\ge2$ use~\eqref{eq:bregman-power} on each weighted
coordinate. For $1<p<2$ write $a,b$ for vectors in the
unweighted coordinates $w_e^{(1-p)/p}f_e$. H\"older gives
\[
 \|a-b\|_p^2\le
 \left(\sum_e |a_e-b_e|^2(|a_e|+|b_e|)^{p-2}\right)
                    (\|a\|_p+\|b\|_p)^{2-p}.
\]
Apply this to consecutive flows and use their upper bound
$\|f_K\|_w$. The zero case is immediate.
\end{proof}

\begin{lemma}\label{lem:discount}
For exact solves the aggregate credits in any interval can be
reached from its supply by a flow of norm at most twice the
minimum norm to the final closed set. At an internal interval
the flow $G$ can be chosen so that
\[
       \left\|G-K^{-1}\sum_{j<K} f_j\right\|_w
             \le C_p S K^{-1/R}\|f_K\|_w.
\]
\end{lemma}
\begin{proof}
Proceed upwards. At a bottom interval use the entry flow.
For a child $j$ the difference $f_{j+1}-f_j$ has divergence
$r_j-r_{j+1}$, where $r_{j+1}=b-Bf_{j+1}$. This divergence
vanishes on all discarded rows. The destination $r_{j+1}$ is
supported on vertices still closed at return. In particular
one may compare with the child's last active set just before
its own gates expire. The vertices active then are still
active in the restored parent if they belong to it, and $r_{j+1}$
is zero on all newly created vertices. Openings on expiry
only shrink the allowed destination set further.
Hence the forward transfer gives a feasible comparison for the
minimum flow from $r_j$ to the child's final closed set.
A comparison flow need only satisfy the divergence equations
at the active vertices, so the use of dormant edges is allowed.

Apply the induction hypothesis and the reverse transfer, including
the gate payments. We obtain a flow $g_j$ on the parent graph from
$r_j$ to the child credits in parent coordinates, with
$\|g_j\|_w\le2S\|f_{j+1}-f_j\|_w$. The flow
$G=K^{-1}\sum_{j<K}(f_j+g_j)$ has the desired divergence $b-Q$.
Averaging the norms of the $g_j$ and using Lemma~\ref{lem:sumflow}
proves the bound. Choose $K$ so that $C_p S K^{-1/R}\le
\min(1/2,\varepsilon/2)$. This closes the induction and, at the
root, gives~\eqref{eq:criterion} with room for errors
by~\eqref{eq:private}.
\end{proof}

\subsection{Accuracy and time}

Compute feasible $\widetilde f_j$ with norm error $\le\nu_0$ by
Theorem~\ref{thm:explicit} and the grid procedure of
Section~\ref{sec:repair}. Pass the actual residual
$b-B\widetilde f_j$. This is nonnegative, supported on closed
vertices and on the same grid as the input. The comparison
in Lemma~\ref{lem:discount} now uses $f_{j+1}-\widetilde f_j$,
ending at the exact $r_{j+1}$. If $E_d$ is the additive allowance
in the norm bound at depth $d$, we can use
\[
 E_{h_0}=\nu_0,\qquad
 E_d=(1+2S)\nu_0+\LL' E_{d+1}
\]
with $\LL'$ bounding the reverse factor. To see this, the
comparison norm increases by at most $\nu_0$ before transfer,
and the entry approximation adds at most another $\nu_0$ after
transfer. Only the additive error from the child is multiplied
by $\LL'$. In particular
$\nu_0=2^{-C\lceil\log_2 N\rceil^3}$ for a sufficiently large
constant makes the root allowance smaller than
$\varepsilon(P\|b\|_1)^{1/p}/2$ when the call is nonempty.
The weights change by at most a polynomial factor in $N$ per
level, also on a gate's common edge. Thus their logarithmic
range is $O(\log^2 N)$. The common dyadic grid can have
$\log(1/\omega)=O_p(\log^3 N)$ by Section~\ref{sec:repair},
refining the grid of the root supplies. In the explicit solve
on the exposed graph put capacity zero on the active set
and $\tau+1$ on the closed set. It is enough to include the
supplies of active vertices, adding the closed supplies back
only when passing the rates. In particular a closed vertex
with no exposed incident edge needs no solve.

\stitle{The number of exposed records.}
Let $m_I$ include the initially active rows of call $I$, their
exposed edges, and all rows and edges added to this representation
during the call. Count closed endpoints through their incident
edges. Up to polylogarithmic factors the call costs $1+m_I$
outside its children. This includes all $K$ solves and trace
constructions as well as creating and retiring the new gate lists.
The initial size passed to all children together is bounded by
\[
                O(K\LL'(1+D)/M)\,m_I ,
\]
where $\LL'$ now also bounds the number of weight classes and the
outdegree. Indeed each new free vertex has at most $\LL'$ outgoing
edges and $\LL'$ incoming groups from closed leaves. Each group
contributes at most $D$ edges or one gate edge. All other newly
constructed records are dormant. Choose $M$ after $K,D$ so this
bound is at most $m_I/2$. The distortion in Lemma~\ref{lem:discount}
is independent of this choice of $M$.

It remains to count records that become exposed during a call.
At an opening, any edge still dormant belongs to the input
graph or to one of the live constructions. Keep the dormant
incidence lists for each such construction, unlinking a record
at both endpoints on first exposure. A vertex occurs as a
terminal in at most $h_0+1$ live representations. In each it
has at most $\LL'$ outgoing edges, at most $\LL'$ incoming groups
of at most $D$ edges or a gate edge each, and at most $\LL'$
notifications as a leaf. Edges with a free tail were exposed
at creation, so do not enter this count. A gate also has its
own list of $d+1$ edges when opened. Original vertices additionally
pay their input degrees. Insert a newly exposed edge in every
live graph between its creation and the current call. It was
dormant throughout those levels, since it had no open endpoint.
This costs another factor $O(1+h_0)$. Returning to a parent
removes only the records created for its child and preserves
all earlier openings.

Over gates opened by payment, $\sum d\le h_0\|b\|_1$ since a
unit of direct credit passes through at most $h_0$ gates.
For the other opened gates the sum of $d$ is at most
$2\Gamma$ times the number of ordinary and gate openings by
the half-of-leaves rule. Absorb the gate count on the right using
$d>D>100\Gamma$. The scans of untriggered gates at expiry are
charged to the construction that created them. Ordinary openings
are bounded in volume by the available credits, including any
prior counter balances. In the local algorithm these prior
balances total $O_p(\tau)$ over a block. This proves the
$\Ot(\tau)$ bound on the total added sizes across all levels
for the calls used here.

\stitle{Passing rates without copying lists.}
Keep a heap of threshold times for closed counters, using
threshold $d_v/\chi$ in unscaled units at ordinary vertices.
Unexposed
vertices with zero rate need no records. A rate change materializes
the elapsed credit of that counter. At a transition to a child,
only the exposed terminals can have their rates changed from
the input $b$ to $r_j$. Save their old entries on a stack and
restore them on return for the vertices still closed. The input
supply of a newly opened vertex is retained in each call that
needs it in a later solve. One can copy its stack of at most
$1+h_0$ saved inputs at the time it opens. A new gate has zero input. At the
bottom, install the rates for the direct step in the same way
and advance a single clock. Extract all crossed deadlines and
process the simultaneous groups, using the leaf notifications
and a queue of gates to be opened. Distribution work is linear
up to logarithms in the lists visited. Thus passing through an
interval at an unchanged rate requires no visit to that vertex.
No list of all closed vertices is needed.

There are $O(K^{h_0})=O(K\tau)$ calls. Summing the bound on
initial child sizes and absorbing the factor $1/2$ gives
$\sum_I(1+m_I)=\Ot(\tau+\vol(A_{\rm in}))$ for the specified
counter budgets. The logarithmic factors include $K,M$ and
the fixed polynomials in these used by Theorem~\ref{thm:trace}.
Use $N^4$ as the size limit for each trace call. Since each
level changes the extreme weights by at most $N^{O_q(1)}$,
a fixed $O_q(\log^2 N)$ bound on their logarithmic range suffices.
There is no circular assumption on the size. The same counting
argument applies to each prefix up to a first attempted violation
of the size limit. It bounds even the accumulated size by
$\tau\log^{O_p(1)}N<N^4$ for large $N$, ruling out that violation. Take a union bound over the
polynomially many randomized subroutines, conditional on the
previous histories. This proves Proposition~\ref{prop:batch}.
\section{Routing prescribed pairs at one distance scale}\label{sec:game}

We now turn to the construction of the terminal graph. A useful
way to control its energy is to route pairs of nearby vertices.
A different short path for each pair can overload one edge. We
will instead build an averaging process by routing \emph{any}
suitable matching at each round. We need to recover the effect
of the prescribed pairs even when the matchings are chosen
adaptively.

In this and the next section $\LL$ denotes a quantity bounded
by a fixed power of $\log N$, independent of $M$, and $\PP$ a
quantity bounded by a polynomial in $M$ and $\log N$. Different
occurrences can have different bounds. In particular a bound
$\LL$ on lengths and a bound $\PP$ on the number of edges in a
path have different purposes. We allow positive numbers of
logarithmic range $O(\log^a N)$ for a fixed $a$. The number of
stored objects is polynomial in $N$.

\subsection{Adaptive pairings of probability vectors}

For a probability vector $\mu$ and a vector $g$ of independent
standard Cauchy variables put
\[
                 F_g(\mu)=[g^\top\mu]_{-B}^B ,
\]
where the brackets clip to the indicated interval and $B$ is a
large absolute constant. For any real vector $d$, $g^\top d$
is Cauchy with scale $\|d\|_1$. This follows by multiplying the
characteristic functions $\exp(-|t|)$.

\begin{lemma}[Adaptive pairing]\label{lem:sign}
Let $\mu_1,\ldots,\mu_s$ be fixed probability vectors and let
$\pi_i>0$ sum to one. A rule seeing $g$ chooses a fractional
matching with pair weights $m_{ij}\ge0$ for $i<j$ and incident
weight at most $\pi_i$ at $i$. It can use additional randomness.
Keep only pairs with $\|\mu_i-\mu_j\|_1\le d$, $0<d<1/2$.
For every integer $t\ge1$ the retained weight satisfies
\[
  \E\sum_{\rm kept}m_{ij}|F_g(\mu_i)-F_g(\mu_j)|
       \le B\sqrt{2\log(2s)/t}+O(td\log(2B/d)).
\]
\end{lemma}
\begin{proof}
Call the left side $a$. Start a token $I_0$ with law $\pi$.
For each step $j$ independently draw a new projection $g_j$,
a matching by the same rule, and a fair sign $\xi_j$. Write
$f_j(i)=F_{g_j}(\mu_i)$. At the present token $i$ select an
incident retained pair with probability equal to its weight
divided by $\pi_i$, staying put on the unused probability.
Send it to the endpoint of larger $f_j$ if $\xi_j$ is positive
and the other endpoint otherwise, breaking ties consistently.

Averaged over the sign this preserves $\pi$ for each realization
of the projection and matching. In particular $I_j$ is independent
of $g_j$ and $\E[\xi_j f_j(I_j)]=a$. The future uses fresh
randomness with the \emph{same fixed} vectors, so the pair
$(I_j,I_t)$ is independent of $g_j$. Its vectors have $1$-norm
distance at most $td$. By the Cauchy tail,
\[
 \E|f_j(I_j)-f_j(I_t)|\le
          \E\min(2B,td\,|\mathrm{Cauchy}|)=O(td\log(2B/d)).
\]
Sum over $j$ and use
$\sum_j\xi_j f_j(I_t)\le\max_i\sum_j\xi_j f_j(i)$.
Conditional on all projections the expected maximum is at most
$B\sqrt{2t\log(2s)}$ by the exponential moment bound for
independent signs. Divide by $t$.
\end{proof}

We will take $t$ a large constant times $\log(2s)$ and $d$ a
sufficiently small inverse polylogarithm. Then pairs with small
true distance can contribute only a small constant in expectation,
even when the choice of pairs depends on the projection.

\subsection{A game for a list of pairs}

A token is a copy of a vertex with positive mass. Multiple tokens
can be at one vertex. Prescribe disjoint pairs of tokens with
equal mass at their two ends. Write $b$ for the sum of the
pair masses. During the game a matched link of mass $m$ between
tokens $i,j$ of masses $a_i,a_j$ exchanges $m/2$ in each
direction. This is a stochastic step preserving the mass vector.
Several links can be used simultaneously if their total incident
mass at each token is at most its mass.

\stitle{Packing paths.}
In a graph with edge lengths at least $h/H$, let $D\ge h$ be a
distance budget. Given arbitrary source and destination amounts
and capacities $Cw_e$, pack paths between any source and destination
with room. We can ensure that each used path has length at most
$2D$ and that after deleting saturated edges no remaining pair has
distance at most $D$. Work is linear in the total graph and list
size up to a polynomial in $H,D/h$ and logarithms.
Indeed round lengths up in units of $h/H$ (or a smaller unit by
a constant factor). Every path of true length at most $D$ then
has rounded length at most $2D$. Maintain integer distances to
the remaining destinations, capped just above the rounded
budget. One may use a common root with terminal links of one
integer unit, adding one to the budget. When a shortest-path
witness is lost, scan for another outgoing witness at the same
label and increase the label if necessary. A rejected incidence
at a fixed label cannot later become valid, since neighbor labels
only increase. Store reverse witness lists to find the affected
vertices on a change. The labels remain lower bounds, and once
they have witnesses they are exact by following the strictly
decreasing labels. This costs one incidence scan per label up
to constant factors. Maintain the eligible sources by their
labels. Sending the minimum of the two remaining amounts and
the path bottleneck ends a token or saturates an edge. Tracing
a path and updating its residual capacities takes $O(1+HD/h)$
steps. Coincident tokens can be paired at zero length. The
same implementation works with unlimited destinations.

\begin{lemma}[Short pairs]\label{lem:game}
Suppose the prescribed pairs have distance at most $h$, the
edge lengths are at least $h/H$, $D/h\le\LL$, $D\ge h$ and
$H\le\PP$. For any $C>0$ one can obtain one of these outcomes
with high probability.
\begin{enumerate}
\item Deleting edges of total weight
$O(bHD/(Ch))$ leaves pairs of total mass $\Omega(b)$ at
distance greater than $D$.
\item A list of $\LL$ stochastic steps, each with actual
links routed on paths of length at most $2D$ and load at most
$Cw_e$ on each edge. In their product the rows for the endpoints
of pairs of total mass at least $b/2$ have overlap at least $1/2$.
The identities of these pairs are supplied.
\end{enumerate}
Here overlap is the sum of coordinatewise minima. Work and
storage are linear in the graph and list sizes times $\PP$.
\end{lemma}
\begin{proof}
Start with point mass labels $\mu_i$ at the individual tokens.
In each step update the rows by left multiplication by the
new stochastic matrix. Its product with a vector is computed
by the stored sparse steps. For each prescribed pair estimate
$\|\mu_i-\mu_j\|_1$ by the median of
$|g^\top(\mu_i-\mu_j)|$ over $\LL$ fresh Cauchy vectors, shared
by all pairs. This test uses the untruncated inner products. With high probability every distance above
$1/2$ is estimated to relative error $1/8$ and all distances at
most $1/2$ are estimated below $3/4$. This is the binomial tail
bound, since the median of the absolute standard Cauchy is one.
If at least half the mass has estimate at most $3/4$, return
those pairs. Their true distances are at most one.

Otherwise pairs of mass at least $b/2$ have distance at least
$1/2$. Take another fresh projection and a uniform threshold
in $[-B,B]$. For each such pair there is a constant probability
that its projections are separated by more than $1/4$ and
both are inside $[-B,B]$, by stability and the marginal tails.
Thus with constant probability, a constant fraction of the total
mass has its two clipped scores on opposite sides of the
threshold, each at least $1/16$ away. Use all pairs with that
margin, or do nothing if their mass is below a sufficiently
small fixed fraction of $b$.

Use the high endpoints as sources and the low endpoints as
destinations, and run the path packing above. If less than a
quarter of this requested mass is sent, at least half of the
requested mass is on pairs neither of whose endpoints is
exhausted. Deleting the saturated edges separates them. The
sum of their deleted edge weights is at most the number of
hops times the packed mass divided by $C$, as claimed. Otherwise
apply the stochastic exchanges on the packed links, irrespective
of which endpoints they paired.

To bound the number of rounds, use the sum of the row entropies
weighted by $\pi_i=a_i/(2b)$. It lies in $[0,\log s]$, where $s$
is the number of tokens. The change is nonnegative. Indeed one
may average matched portions first and then average the portions
belonging to the same token. For two matched rows the mean entropy
increase per unit mass is at least a constant times the squared
$1$-norm distance, by Pinsker's inequality applied to their
midpoint.

Condition on the past before the fresh threshold projection.
Unless the deletion outcome has probability bounded below by a
positive constant, the expected normalized mass of packed links
with a constant projected gap is bounded below by a positive
constant. Apply Lemma~\ref{lem:sign} to the packing rule with
weights divided by $2b$, taking a null matching on a deletion
or skipped step. It follows, with suitable inverse-polylogarithmic
$d$, that the expected normalized mass matched at true distance
greater than $d$ is bounded below by a positive constant.
This gives expected entropy increase $\Omega(d^2)$.
The sum of the expected increases is at most $\log s$, and the
sum of the conditional probabilities of deletion before stopping
has expectation at most one. Hence the expected number of rounds
is polylogarithmic. Cap a run at a constant multiple of this
bound and retry independently $O(\log N)$ times. The few
inaccurate stopping tests can be accounted for by coupling to
a process correcting any inaccurate test and taking a union
bound over the capped number of draws.

Only small constant additive precision is needed in projecting
a probability vector. For example truncate the Cauchy inputs
at a sufficiently large polynomial, and round to an inverse
polynomial grid using inversion of the Cauchy distribution.
This costs a polylogarithm per draw. To evaluate the distribution
function use the reciprocal and half-angle identities for
arctangent followed by its power series on $[-1/2,1/2]$,
with square roots found by bisection. A comparison within the
chosen tolerance can be discarded with negligible total probability.
All row sums are one. We can use slightly smaller margins in the
analysis of a rounded decision and apply Lemma~\ref{lem:sign}
to the ideal projection with the rule using rounded values.
This proves the lemma in the stated model.
\end{proof}

\stitle{Using overlaps without listing the rows.}
Starting at a token and following the steps in reverse chronological
order gives its product row. For two rows of overlap at least
$1/2$, take the common submeasure at the ending token and normalize
by a factor at most two. Couple the two walks there and reverse the
second one. This gives a route between the prescribed endpoints.
Its expected traffic on any link is bounded by twice the traffic
of the two unrestricted walks. Given arbitrary amounts on certified
pairs, an upper bound on their link loads is therefore computed by
propagating these amounts from both ends through the sparse steps
and multiplying by two. If each pair sends at most its mass, the
load on each link is at most twice the link mass, by stationarity.
For total requested mass $a$, the sum of these upper bounds is
at most $4a$ per step. Each route has at most twice as many
links as there are steps. These properties also hold for a
distribution over starting tokens if the corresponding mixture
of rows has the required overlap.

\subsection{A cover with short routes}

We need the following consequence for a whole distance scale.
Use weights $w_e$ for edges and positive vertex masses $W_v$.
They are integer multiples of a common dyadic unit, using
$O(\log^a N)$ bits in these units. In our uses they are sums
of powers of two with logarithmic range $O(\log^a N)$.
Put $V_0=\sum W_v$.
All weights and masses in this subsection can be rescaled by
the same factor.

\begin{lemma}[Cover at scale $h$]\label{lem:cover}
Let all lengths be at least $h/H$, $2\le H\le\PP$.
For $2\le B_0\le\PP$, in $m\PP$ work, with high probability
we can delete edges of total weight $\le V_0/B_0$ and find
clusters in the remaining graph with the following properties.
\begin{enumerate}
\item Every vertex belongs to $\LL$ or fewer clusters, its
radius-$h$ ball is contained in some cluster, and each cluster
has weak diameter at most $\LL h$. Nonnegative functions
$\lambda_C$ supported on the clusters sum to one and
$\sum_C|\partial_e\lambda_C|\le \LL\, a_e/h$ for every
surviving edge of length $a_e$.
\item Mark exceptional vertex-cluster incidences of total
$W$-mass at most $V_0/B_0$. Within each cluster any demands
between nonexceptional members with endpoint loads $\le W_v$
can be routed on walks in the original graph of length $\le\LL h$
and at most $\PP$ hops. Simultaneously across clusters, edge
loads are at most $\PP w_e$.
\item Given just the two endpoint marginals in each cluster
of total demand $b$ across clusters, one can compute upper bounds
$m_f$ on the resulting edge loads in $m\PP$ time, satisfying
\[
   m_f\le\PP w_f,\qquad \sum_f m_f\le\PP b,\qquad
                          \sum_f a_f m_f\le\LL h b .
\]
\end{enumerate}
When $H,B_0$ are bounded independently of $M$, all $\PP$ bounds
in this lemma can be replaced by $\LL$.
\end{lemma}

\begin{proof}
We give the construction, including how to keep the work small
when the masses are very unequal.

\stitle{Forming a cover.}
Independently draw a nonnegative geometric integer $X_v$ at
each vertex with $\Pr(X_v\ge k)=2^{-k}$. Assign $u$ to a
maximizer of $4hX_v-\dist(v,u)$ with fixed tie breaking.
Multi-source Dijkstra implements one partition. With high
probability every radius is $O(h\log N)$. At a fixed $u$
the probability of a gap greater than $2h$ between the best
and second scores is at least $1/2$. For each candidate winner,
condition on all other scores and use that, conditional on
winning, it exceeds its least winning integer by at least one
with probability $1/2$. A gap greater than $2h$ puts the ball
at $u$ in one cluster. Take $O(\log N)$ partitions. For each
cluster use $\min(1,\dist(v,V\setminus C)/h)$ and normalize the
functions at each vertex by their sum. The sum is at least one
on success. The asserted variation follows from the triangle
inequality and the overlap bound. Distances to complements
can be computed by starting at boundary edges and searching
inside the disjoint parts of each partition.

\stitle{A sparse averaging schedule.}
Temporarily make the masses integral by scaling. In each cluster
put $W_v$ consecutive slots at each member $v$. Pad the list to
length $2^l$ by repeating an initial part once, so each vertex's
mass at most doubles. Split its intervals into aligned dyadic
blocks, $O(1+l)$ per member, using one token per block. Here
$l=O(\log^a N)$ after enlarging $a$ to at least one. In round
$j=0,\ldots,l-1$ average each slot with the slot obtained by
flipping bit $j$ of its zero-based index. This gives the common
uniform mean after $l$ rounds. It can be implemented on the blocks.
A flip maps a dyadic block to a dyadic block. The overlap of
the two interval partitions has linear list size, and gives
the exchange weights. A block larger than $2^j$ maps to itself.
For a smaller block the slots it receives already agree by
the previous lower-bit averages. Thus the ideal process stays
constant on each token and the compressed schedule is exact.
The list of exchanges, counting every layer, uses $m\LL$ records.
Its total mass at a vertex, across all clusters, is $\le\LL W_v$.

\stitle{Realizing the exchanges.}
Use a separate pair of tokens of equal mass for each exchange.
Fix $h'=O(h\log N)$ bounding every cluster diameter, with the
same bound throughout all attempts. All requested pairs have
distance at most $h'$ at the start of an attempt. Use
Lemma~\ref{lem:game} with this bound and hop parameter $Hh'/h$.
Put $D=s h'$ where $s=\lceil 2\log_2(4V_0/\min_v W_v)\rceil$.
Thus $D/h\le\LL$. On the second outcome save the
steps for the covered exchanges and repeat on the rest.
Stop when the remaining mass is $\le\epsilon V_0$,
where $\epsilon=1/(100B_0)$. This takes $\LL$ games since the total requested mass is
at most $\LL V_0$ and each successful game halves what
remains. The dependence here on $B_0$ is only logarithmic.
On the first outcome keep the deletions, discard the schedules
and start a new cover on the remaining graph.

\stitle{Counting failed attempts.}
Each failure takes pairs of total mass $\Omega(\epsilon V_0)$
from distance at most $h'$ to distance greater than $s h'$.
This is the separation property behind parallel-greedy graphs
in~\cite{BHHT}. At our logarithmic stretch there is a direct
weighted argument. In the current graph define
\[
   k_v(z)=2^{-\dist(v,z)/h'},\qquad
   Z_v=\sum_z W_z k_v(z),\qquad
   \Phi=\sum_v W_v\log(Z_v/W_v),
\]
with $2^{-\infty}=0$. Deletions only decrease the $Z_v$.
For a separated pair $u,v$ use primes for the new quantities.
Before deletion, $k_v(z)$ dominates both $k'_v(z)$ and
$k'_u(z)/2$ by the triangle inequality. After deletion at least
one of the two new distances to $z$ exceeds $s h'/2$.
The smaller of these two terms is therefore at most $2^{-s/2}$.
Summing their maximum gives
\[
       Z_v\ge Z'_v+Z'_u/2-2^{-s/2}V_0
            \ge Z'_v+Z'_u/4 ,
\]
since $Z'_u\ge W_u$. Interchanging the endpoints gives
$Z_v Z_u\ge(5/4)^2 Z'_v Z'_u$. Multiply the log decrease by
the mass of each separated pair and sum. The incident mass
at $v$ is at most $\LL W_v$, so $\Phi$ drops by at least
$\Omega(\epsilon V_0)/\LL$. It stays nonnegative and starts
at most $\sum_v W_v\log(V_0/W_v)\le V_0\log |V|$ by entropy.
Consequently there are at most $\LL/\epsilon$ failures.
In each, the removed weight is bounded by
$\LL H V_0/C$ by Lemma~\ref{lem:game}. Choose the path capacity
multiplier $C$ sufficiently large in terms of $H,B_0$ and
logarithms, still at most $\PP$. This gives the claimed
deletion budget. All tests use fresh randomness conditioned on
the past and can be capped with the indicated high probability.

\stitle{From successful links to routes.}
In the final cover skip the remaining unserved exchanges, staying
in place on their mass portions. Both the ideal and modified
averaging steps preserve token masses. Starting at a vertex,
choose a token there in proportion to its mass and follow the
ideal row walk in reverse order of the layers. Compute the
expected number of skipped exchanges used in this ideal walk
by backwards propagation of their indicators. The sum of these
numbers weighted by the padded masses is at most twice the
skipped mass, by stationarity. Declare the vertex exceptional
in this cluster if its expectation exceeds $1/8$. Thus the
exceptional incidence mass is at most $16\epsilon V_0$.
For a nonexceptional vertex the modified ending law differs
from the common ideal law by at most $1/8$ in total variation.
Indeed we may couple the walks up to their first skipped exchange.
Any two nonexceptional ending laws therefore overlap by at
least $3/4$.

Use the overlap construction first on these layer walks and
then on each served exchange, using the corresponding game.
At the first step propagate the two endpoint marginals in
each cluster through the modified layers, multiplying by two.
This bounds the load on every exchange by a constant times
its mass and the sum by $\LL b$. Now propagate the resulting
bounds from the two ends of each exchange through its game's
sparse steps, again multiplying by two. Stationarity bounds
each packed link's load by a constant times its packed mass
and the total by $\LL b$. Only two common-part restrictions
are used. Each game step carries at most $Cw_f$ on an original
edge $f$, each packed path has length at most $2D$ and at most
$2HD/h$ hops, and there are $\LL$ games and steps in the final
attempt. Adding the computed bounds on the packed paths gives
exactly the three asserted estimates on $m_f$. This argument
also bounds the length and hop count of every resulting walk,
since it concatenates at most $\LL$ packed paths.
\end{proof}

\subsection{Reducing the number of edges}

We record a consequence that avoids an additional sparsification
assumption for nonquadratic powers.

\begin{lemma}\label{lem:edges}
On a supplied graph of the stated weight range one can replace
the edges, keeping every vertex, so that all $q$-energies are
preserved within $\LL$. The output has dyadic weights and an
orientation of maximum outdegree $\LL$. Work is $m\LL$ with
high probability.
\end{lemma}
\begin{proof}
Round weights down to powers of two and handle each class
separately. There are $\LL$ classes. In an unweighted class
use Lemma~\ref{lem:cover} with unit lengths, $h=1$, $H=2$,
$B_0=100$ and masses the current degrees. Omit isolated vertices.
Set aside the deleted edges and every edge incident to a
vertex exceptional in any cluster. There are fewer than half
as many set-aside edges as input edges. Assign each other edge
to a cluster containing both ends by the ball property.

In each cluster use the dyadic averaging schedule just described
on the nonexceptional members, with their degree masses. Add
one edge of the exchanged weight for every flip link between
distinct vertices. The degree-weighted deviation from a common
constant is bounded by $\LL$ times this graph energy.
Indeed start the walk from a uniform padded slot. Its ending
slot is independent uniform, and H\"older along the $l$ steps
bounds the expected $q$th power difference by $l^{q-1}$
times the expected sum of the step costs. Multiplying by the
padded length gives the assertion by Jensen, taking the
constant to be the padded mean. The sum of the energies of
edges assigned to the cluster is at most $2^{q-1}$ times
this degree-weighted deviation. This proves the required
lower bound on the replacement energy.

For the other direction each layer's exchanges have endpoint
masses bounded by twice the degrees. Route them by the cover
lemma. Path H\"older and the load bound give total replacement
energy at most $\LL$ times the current graph energy. Recurse
on the set-aside edges. The indicated lower bound covers each
original edge once and the upper bound sums over $O(\log N)$
depths. There is no multiplication of distortions across depths.

Orient an exchange from the smaller dyadic block. Its image in
a layer can meet at most one block of at least its size, by
alignment. There are $\LL$ blocks, layers, clusters, depths
and weight classes per vertex, which gives the outdegree bound.
All new weights before restoring the class multiplier are positive
integers bounded by a polynomial in the input size. Round down
to powers of two once more.
\end{proof}
\section{Compressing the minimum power energy}\label{sec:trace}

We prove Theorem~\ref{thm:trace}. Suppose for a moment that we
associate to each original vertex a probability distribution
on retained vertices, fixing terminals. Interpreting a removed
value as the mean of its distribution immediately gives one
direction of energy comparison, by Jensen. The other direction
requires the distributions to vary slowly, and to refer to
values that are cheap to reach. We first do this for a prescribed
edge metric. We then change the metric to control the total
charge on every edge. It is important to bound even the largest
single charge by $\PP$, since it determines the number of
metrics used.

\subsection{Retaining a few more vertices}

In each component with a terminal choose a maximum spanning tree.
In addition to the terminals retain $O(m/M)$ vertices so that
each remaining tree component has at most $M$ original incidences.
Process the tree upwards, keeping the sum of the incidence counts
of the subtrees still joined to the current vertex. At $M$ or
more, retain this vertex and pass zero upwards. Always pass zero
at a terminal. The charged subtrees for the extra vertices are
disjoint. Call the retained set $A$ and its members anchors.

For $v\notin A$ let $z_v$ be the largest bottleneck of a path
to an anchor. A tree path attains it by the maximum spanning
tree property. Stop at the first anchor. The path $R_v$ has at
most $M+1$ edges. The bottlenecks can be computed by a search
from all anchors on the tree in order of decreasing bottleneck.
One can then list the short paths in $O(mM)$ work. If $w_{uv}>z_v$, then $u\notin A$,
$z_u=z_v$, and the whole tree path between the endpoints has
weight above $z_v$ and misses $A$. Thus the components formed by
these edges have a common $z$, at most $M$ incidences, and
every leaving edge has weight at most $z$.

In such a component cap internal weights at $(2M)^{q+2}z$.
This changes the trace on $A$ by at most a constant. To see
the nontrivial direction take any labeling of the capped graph.
Form the union of the intervals between the endpoint values
of the capped edges of this component. Apply to all its values
the map obtained by integrating the indicator of the complement
of this union from zero. It is $1$-Lipschitz, it closes each
of these intervals, and no value moves by more than
\[
 \sum_{e\ \mathrm{capped}}|\partial_e x|
 \le\left(\frac{M^{q-1}\cE_{\rm component}(x)}
                    {(2M)^{q+2}z}\right)^{1/q}.
\]
Here the energy uses capped internal weights. The change on
leaving edges is paid by their original energy and the $q$th
power of the displacement bound times $Mz$, up to a constant
by the triangle inequality. Sum over the components. Anchors
do not move.

Round the resulting weights down to powers of two and reuse
$w$ for them. Put $W_v=\sum_{e\ni v}w_e$. Each vertex on $R_v$
has a remaining route to an anchor of bottleneck at least $z_v$,
so capping leaves every edge there at weight at least $z_v$
before rounding. Thus $R_v$ uses weights at least $z_v/2$, while
$W_v\le\PP z_v$ for every nonanchor. An edge of such
a path is used only from the same unanchored tree component.
With $R_v$ empty at anchors we have, for any positive lengths
$a_e$ and $L_v=\sum_{e\in R_v}a_e$,
\begin{equation}\label{eq:fallback}
 \sum_{v:e\in R_v} W_v\le P_0w_e,\qquad
 \sum_v W_v L_v^q\le P_0 Z,\qquad Z=\sum_e w_e a_e^q .
\end{equation}
The second inequality follows by path H\"older. Here $P_0$
is a fixed polynomial in $M$, enlarged for both bounds.

\subsection{The comparison for one metric}

\begin{lemma}\label{lem:metric}
For positive lengths $a_e$ of the stated logarithmic range and
any integer $1\le t\le\PP$, in $m\PP$ work we can construct
a graph $H_a$ on
$A$ and at most $m/(Mt)$ additional vertices, and nonnegative
numbers $c_e$, with the following properties with high probability.
For any labeling of $H_a$ there is a labeling of the normalized
graph agreeing on $A$ of no greater energy. Conversely any
labeling $x$ of the normalized graph extends from $A$ to $H_a$
at cost at most $\sum_e c_e w_e|\partial_e x|^q$, where
\begin{equation}\label{eq:width}
      \max_e c_e\le R,\qquad
                 \sum_e c_e w_e a_e^q\le LZ,\qquad
                    R\le\PP,\quad L\le\LL .
\end{equation}
The bounds $R,L$ are independent of $t$.
\end{lemma}

We give the construction in three steps. All paths below are
used only for bounding energy. We need to compute the coefficients
in~\eqref{eq:width}, but need not list the full distributions
on paths.

\stitle{Step 1. Short routes to anchors.}
Increase the lengths first to
$a'_e=a_e+(L_u+L_v)/H$ on $e=uv$. Choose $H\ge2$ with
$H^q\ge P_0$, so that $\sum w_e(a'_e)^q\lesssim_q Z$
by~\eqref{eq:fallback}. Process increasing dyadic scales $h$
from below $\min a_e$ to above all $L_v$. At one scale take
as targets all vertices with $L_v\le h$, including the anchors.
Try to send $W_v$ from each nontarget to any target with
capacities $Cw_e$ reset at each scale. Use the maximal packing
of Section~\ref{sec:game} at budget $h$. Stop each path on first reaching a target, so we can
omit all edges joining targets. Every remaining edge has
length at least $h/H$, so the hop bound is $O(H)$. Append the target's original route $R_u$ to each
path ending there. A target can use its own route directly.
Keep the assignment at the first scale $h_v$ that sends all
$W_v$ units from $v$. For later scales increase the length
of each edge saturated in the packing by $2h$. The appended
tree routes do not affect saturation.

Write $a''$ for the final lengths. We can take $C\le\PP$ so that
\begin{equation}\label{eq:raised}
                         \sum_e w_e(a''_e)^q\lesssim_q Z .
\end{equation}
Indeed, at scale $h$ the saturated edges have total weight
at most $O(H/C)\sum_{v:L_v>h}W_v$. On one edge the added
lengths are distinct dyadic values. Their sum raised to the
$q$th power is at most a constant times the sum of their $q$th
powers. Sum the bounds with multiplier $h^q$ and use
\eqref{eq:fallback}, taking $C$ at least a sufficiently large
multiple of $HP_0$.

Set $D_v=\dist_{a''}(v,A)$. We claim $D_v\ge h_v/2$ at nonanchors.
At the preceding scale $v$ still had unsent mass, hence had
no route of length at most $h_v/2$ to the targets after
the saturated edges were lengthened. The first scale is
covered by $\min a_e$. It follows that each $v$ has a saved
distribution on anchor paths of original $a$-length at most
$6D_v$ and hop count $\PP$. Weighted by $W_v$, their load
on $e$ is at most $\PP w_e$. Indeed each packing respects
its capacities, and each target $u$ receives at most $CW_u$
from the last edges of incoming paths. Use~\eqref{eq:fallback}
for the appended routes and sum over $\LL$ scales. The lists
of saved paths have total size $m\PP$. Also
\begin{equation}\label{eq:distance-volume}
      \sum_v W_v D_v^q\lesssim_q P_0 Z
\end{equation}
by applying~\eqref{eq:fallback} with $a''$.

\stitle{Step 2. Slowly varying distributions.}
For a nonanchor use the two dyadic levels bracketing $D_v$.
Give them the linear interpolation weights, summing to one.
Equivalently at level $h$ the weight is a piecewise linear hat
equal to one at $h$ and zero outside $[h/2,2h]$. On the induced
band $X_h=\{h/2\le D_v\le2h\}$ let $V_h=\sum_{v\in X_h}W_v$.
Equation~\eqref{eq:distance-volume} gives
$\sum_h h^q V_h\lesssim_q P_0 Z$.

On each band apply Lemma~\ref{lem:cover} with lengths
$a''_e+h/H_2$ and parameters $H_2,B_0$ with $H_2^q,B_0$
at least sufficiently large multiples of $P_0$. Both may
be taken $\le\PP$. Each cluster gets a distinct label.
Its associated anchor distribution is obtained by choosing
a nonexceptional member $u$ proportionally to $W_u$, then
taking its saved anchor path. A member $v$ uses the cluster
label with weight given by the hat times $\lambda_C(v)$,
except at an exceptional incidence where it uses its own
individual label of that band with the same weight. This
individual label uses the saved anchor distribution of $v$.
A cluster without nonexceptional members requires no common
label. Give each anchor its own distinct label, of unit mass
at itself. Denote the resulting probability vector of labels
at $v$ by $\Lambda_v$. Each has at most $\LL$ nonzeros.

For $e=uv$ set $\delta_e=\TV(\Lambda_u,\Lambda_v)$ and
$R_e=\max(D_u,D_v)$. The crucial estimate is
\begin{equation}\label{eq:tv}
                      \sum_e w_e\delta_e^q R_e^q\le\LL Z .
\end{equation}
If $R_e>4\min(D_u,D_v)$ then $R_e\le2a''_e$. Two anchors
contribute zero. Otherwise the two distances are comparable,
and each contributing $h$ is comparable to $R_e$. The
difference of the hat weights is at most $2a''_e/h$, including
when one endpoint is outside the band. On edges surviving
in the band with no exceptional incidence at either endpoint,
the cover functions give variation at most
$\LL(a''_e+h/H_2)/h$. For the remaining band edges use
the trivial bound. Deleted edges and edges incident to any
exception there have total weight $\le2 V_h/B_0$.
Thus the additional terms beyond~\eqref{eq:raised} are at most
$\LL\sum_h h^q V_h(H_2^{-q}+B_0^{-1})\le\LL Z$.
This proves~\eqref{eq:tv}.

\stitle{Step 3. Edges on the retained variables.}
The anchor distributions associated with all labels together
have at most $mP_1$ entries for some $P_1\le\PP$ independent
of $t$. Indeed take the union of the lists of the members
of each cluster, using the overlap bound and the total size
of the saved assignments. For a label of list size greater
than $MtP_1$ introduce a single new free vertex in place of
its distribution. Use the other distributions explicitly.
There are at most $m/(Mt)$ such new vertices.

For each original edge $e=uv$ cancel the common part of
$\Lambda_u,\Lambda_v$. If $\delta_e>0$ normalize the two
unmatched parts, each of mass $\delta_e$, and choose labels
from them independently. Replace each label by a sample
from its explicit distribution or its new free vertex.
Insert the graph edges between the resulting values of total
weight $w_e\delta_e^q$, in proportion to the pair probabilities.
This is deterministic enumeration of at most $\PP$ entries
per original edge. Drop loops. For any choice of the retained
values assign each old vertex the mean of its label distribution,
using the new free values where appropriate. Its drop across
$e$ equals $\delta_e$ times the mean unmatched difference.
Jensen proves the first assertion of Lemma~\ref{lem:metric}.

For the opposite direction take a labeling $x$ on the original
vertices. Set each new free value to the mean of its associated
anchor distribution. By Jensen we may bound the cost using
the full distributions for every label. Compare the anchor
drawn on the $u$ side to $x_u$, use the direct edge $uv$,
and compare $x_v$ to the other draw. The $q$th power is
at most $3^{q-1}$ times the sum of these three costs.
The middle term costs at most $w_e|\partial_e x|^q$ before
this factor.

\stitle{Computing the edge charges.}
On each side assign mass $w_e\delta_e^q$ to the unmatched labels
in proportion to their remaining probabilities. The total
starting from $v$ is at most $W_v$. Let $b_h$ be the mass on
both sides assigned to labels of band $h$. Anchor labels need
no routing, and~\eqref{eq:tv} implies
\begin{equation}\label{eq:bh}
                         \sum_h h^q b_h\le\LL Z.
\end{equation}
For an individual label take its saved paths. For a common
cluster label use Lemma~\ref{lem:cover} to reach the random
nonexceptional member, and then that member's saved paths.
The total sent in each cluster is at most the sum of $W_v$
over its nonexceptional members. Hence at most $W_u$ is sent
to each member $u$ in that cluster. A factor two suffices
to account for arrivals and departures together. A vertex
belongs to only $\LL$ clusters. The endpoint marginals for
the cover lemma are computed by summing the starting masses
at the labels and distributing their totals proportionally
to $W_u$. We never need to list every pair of endpoints.

The resulting walks in band $h$ have $a$-length $\le\LL h$
and at most $P_2\le\PP$ hops. In $m\PP$ time we have upper
bounds $m_{hf}$ on the mass using each edge $f$, with
multiplicities, such that
\[
 m_{hf}\le\PP w_f,\qquad
 \sum_f m_{hf}\le\PP b_h,\qquad
 \sum_f m_{hf} a_f\le\LL h b_h .
\]
These follow by adding the cover bounds to the loads of the
saved paths. Use lengths $a_f+h/P_2$ when applying H\"older
to an individual walk. Its length is still at most $L_2 h$
for a known $L_2\le\LL$. Thus the sided costs of the band are
bounded by
\[
       \sum_f
        \frac{(L_2 h)^{q-1}m_{hf}}{(a_f+h/P_2)^{q-1}}
                            |\partial_f x|^q .
\]
The coefficient divided by $w_f$ is at most $\PP$.
Multiplied by $a_f^q$ and summed over $f$, the coefficients
give at most $\LL h^q b_h$. Add the direct terms and use
\eqref{eq:bh}. This proves both bounds in~\eqref{eq:width}
and concludes the proof of Lemma~\ref{lem:metric}.

\subsection{One graph for all potential values}

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
Use known upper bounds $R,L\ge1$ in Lemma~\ref{lem:metric},
increasing $R$ to at least $L$. Start with $u_e=1$. In each
iteration set $a_e^q=u_e/w_e$, construct $H_a$ and its charges,
and replace $u_e$ by $u_e(1+c_e/R)$. Use
$t=\lceil R\log(2m)/L\rceil$ iterations, rounding the logarithm
up if necessary. After $t$ iterations
\[
   \log\sum_e u_e\le \log m+t L/R,\qquad
   \log u_e\ge\sum_{\rm iterations} c_e/(2R).
\]
Indeed $\sum c_e u_e\le L\sum u_e$ by~\eqref{eq:width}.
Thus each average charge is $O(L)$, and all $u_e$ stay
polynomially bounded. In particular all length ranges used
above meet the logarithmic bound. The order of parameter
choices is important. The path and charge bounds precede the
choice of $t$, which affects only the enumeration cutoff
in Step 3.

Take the union of the $t$ graphs with weights divided by $t$,
sharing precisely $A$. The additional free variables are
disjoint, so in total there are at most $m/M$ of them besides
the extra anchors. For any fixed values on $A$, minimize over them
separately. The lower bound follows from the first assertion
of Lemma~\ref{lem:metric} in each copy. For the upper bound,
use the same minimizing original extension in every copy and
the average charge bound. Minimize also over the extra anchors.
The normalization has cost only a constant factor.

Remove edges of weight below $w_{\min}/N^{C_q}$ for a sufficiently
large fixed $C_q$, where $w_{\min}$ is the smallest input weight.
For fixed terminal values of range $U$ in a component, all free
values can be clipped to that range. The removed energy is
at most $m\PP\,w_{\min}U^q/N^{C_q}$, whereas an original path
between the extreme terminals gives a lower bound
$w_{\min}U^q/m^{q-1}$. Work component by component and take
$N$ at least the size bound up to a fixed polynomial rescaling.
This loses at most a constant. No original output edge has
weight above the maximum input weight before parallel edges
are combined. Apply Lemma~\ref{lem:edges}, preserving the trace
by minimization. The resulting weights are in the claimed
range. Since all oracle calls use fresh randomness conditionally
on the preceding metrics, the simultaneous guarantees follow by
a union bound. This proves the theorem.
\end{proof}
\section{From power costs to linear costs}\label{sec:explicit}

Here we prove Theorem~\ref{thm:explicit}. A uniform piecewise
linear approximation of a power over a whole interval to high
accuracy can take many pieces. We only need an upper bound that
is good at one point, halfway from our present flow to an unknown
optimum. Placing the breakpoints relative to the present flow
achieves this for \emph{every} possible optimum at once.

\subsection{One minimum-cost flow halves the error}

Consider a box-constrained flow problem with fixed balances
and separable convex cost $J(f)=\sum_e j_e(f_e)$. Include all
absorption arcs in this notation. Suppose all bounds and balances
lie on a common grid of step $\rho$, the interval widths are at
most $W$, and a feasible grid flow $f$ is given. Write $m$ for
the size, counting vertices and arcs. Costs can be real.
We use a positive slope rounding step $\sigma$. The usual
parallel-arc representation of a convex piecewise linear cost
is recalled in~\cite[Section~7]{Wice}. The choice of breakpoints
is what will keep the representation small.

\begin{lemma}[Midpoint interpolation]\label{lem:midpoint}
Let $J_{\rho}^*$ be the least cost of a feasible grid flow.
A single integral minimum-cost flow on
$O(m\log(2+W/\rho))$ records gives a feasible grid flow $f'$
with
\[
      J(f')-J_{\rho}^*
        \le \tfrac12(J(f)-J_{\rho}^*)+2mW\sigma .
\]
The arc costs are integers of magnitude at most $1+L/\sigma$
if every $j_e$ is $L$-Lipschitz and we round its chord slopes
down. It also suffices to approximate each chord slope to
absolute error $\sigma$ by a multiple of $\sigma$.
\end{lemma}
\begin{proof}
On each arc take the piecewise linear interpolant $L_e$ of
$j_e$ at the current value $f_e$, both interval endpoints
and all feasible points
\[
                        f_e\pm 2^k\rho,\qquad k=0,1,\ldots .
\]
It is convex and lies above $j_e$. Let $g$ be any other feasible
grid flow. If $g_e\ne f_e$, the distance $|g_e-f_e|$ is at
least $\rho$. The two breakpoints bracketing $(g_e+f_e)/2$
can therefore be taken between $f_e$ and $g_e$. Indeed the
first positive distance is $\rho$ and subsequent distances
at most double, including the truncated last interval.
On this segment the chord joining the two true endpoint costs
majorizes $j_e$, hence also its interpolation at the midpoint.
Summing, with the unchanged coordinates immediate, gives
\begin{equation}\label{eq:middle}
    \sum_e L_e((f_e+g_e)/2)\le (J(f)+J(g))/2 .
\end{equation}

Round the slopes on each arc on the common grid $\sigma$.
If using approximate slopes take running maxima, which preserve
the absolute error since the true slopes are nondecreasing.
Anchor the new interpolant at the lower endpoint. The total
error at any point is at most $mW\sigma$.
Shift off the lower bounds, adjusting the balances accordingly,
and use a parallel arc for each interval, with that interval's
width as capacity and its slope as cost. Divide amounts by
$\rho$ and slopes by $\sigma$. The inputs are integral.
Filling the cheapest intervals first at each fixed total
realizes the rounded interpolant up to a constant. The
returned integral optimum minimizes that interpolant even
against \emph{real} feasible flows, by network integrality
(or by its residual prices).
In particular we can compare it with the feasible midpoint
in~\eqref{eq:middle}, even if the midpoint is off the grid.
Take $g$ to be a grid optimum and pay the rounding error twice.
\end{proof}

Consequently a cost error $\xi$ against the grid optimum takes
$O(\log(2+mWL/\xi))$ calls by choosing $4mW\sigma\le \xi/2$.
The actual breakpoints and parallel arcs can change at every
call. No estimate of the optimum is needed. We use
Theorem~\ref{thm:mcf} on each of these ordinary flow instances.

\subsection{Continuous solutions and one common grid}\label{sec:repair}

Use supplies $\Delta$, capacities $c$, total mass $\tau$ and
conductances $w$ as in Theorem~\ref{thm:explicit}. Let
$W_0=\max_e\{1,w_e,1/w_e\}$, taking $W_0=1$ without edges.
Use a directed arc to ground for each absorption, at zero
cost. Permit signed flows in $[-R,R]$ on original edges,
where $R=\lceil\tau\rceil+1$. The continuous optimum $f^*$
is acyclic along decreasing prices, so the box leaves a margin
of at least one. A feasible grid start is obtained by allocating
absorption greedily in each component and routing the differences
on a spanning forest. Every tree edge then carries magnitude
at most $\tau$.

Choose $\rho=1/(D_0 2^k)$ with $6m\rho\le1$. Rounding $f^*$
to this grid perturbs absorption by at most $2m\rho$ in total
absolute value. Lemma~\ref{lem:forest} gives a feasible grid
flow within $6m\rho$ per coordinate of $f^*$, inside the box.
The edge costs $j_e(t)=w_e^{1-p}|t|^p/p$ are
$L=(W_0R)^{p-1}$-Lipschitz there. Thus
\[
                   J_{\rho}^*-J(f^*)\le6m^2 L\rho .
\]
For any inverse-polynomial target $\xi$ in $U$, take
$6m^2 L\rho\le \xi/2$ and apply Lemma~\ref{lem:midpoint}
to error $\xi/2$ on the grid. Use $W=\max(2R,\max_v c_v)$.
All integer inputs have $O_p(\log U)$ bits, including the
shifted balances. This gives $J(f)-J(f^*)\le\xi$ in expected
$m\log^{O_p(1)}U$ work. Slopes can be computed using fixed
power evaluations and integer rounding in our model.
All flow calls can be checked and repeated on timeout.

\stitle{Accuracy for the search.}
The cost error bounds $D_J(f,f^*)$ by first-order optimality.
By the inequalities in Lemma~\ref{lem:sumflow},
\begin{equation}\label{eq:gap-to-flow}
 \|f-f^*\|_w^{\max(2,p)}
 \lesssim_p \xi\,\big(1+m^{1/p}W_0^{1/q}R\big)^{(2-p)_+}.
\end{equation}
Thus any inverse-polynomial norm error is available.
For free exits, first choose $\xi$ from this inequality using
upper bounds on the size, mass and weights in all calls. Then
choose a single fine dyadic $\rho$ refining the root supplies
and satisfying the two bounds above. In every call with
supplies on this grid, use this very grid, including for the
capacities zero and $\tau+1$ in the time recursion. There is
no need to refine it again. The logarithm of the denominator
is linear up to fixed factors in the logarithms of the bounds,
the inverse norm error and the root denominator.

\stitle{Recovering the potential.}
Let $x^*$ be a nonnegative optimal price. Each component has
a zero entry by the strict spare capacity. On a spanning forest
integrate the approximate drops
\[
        z_e=w_e^{1-p}|f_e|^{p-1}\sgn f_e
\]
and translate the resulting values to minimum zero in each
component. Call the resulting potential $x$. The exact drops
are given by the same formula at $f^*$. If $r=\|f-f^*\|_\infty$,
the scalar power law gives
\[
   \|x-x^*\|_\infty
       \lesssim_p m W_0^{p-1} R^{(p-2)_+} r^{\min(1,p-1)} .
\]
Indeed the error accumulates on at most $m$ tree edges,
and taking the minimum changes the translation by at most
the largest accumulated error. Set prices to zero at vertices
with $c_v\ge\tau+1$, which can only improve this bound.
All prices are polynomially bounded in $U$, so the dual
objective is polynomially Lipschitz on this box. Since
$r\le W_0^{1/q}\|f-f^*\|_w$, taking $\xi$ polynomially
small in~\eqref{eq:gap-to-flow} suffices for the requested
primal--dual gap. Check the result directly. This proves
Theorem~\ref{thm:explicit}.
\section{Exact local transport}\label{sec:transport}

When $p=1$, an optimal potential is $1$-Lipschitz. Thus a unit
of supply at price $r$ can pay for at most $r$ steps. Many of
these steps may lie in a region we already know. Consider two
sources, one on the boundary and one a thousand steps inside.
If both need ten more steps of exploration, we would like to
give them the same search budget. A constant-factor estimate
of the whole distance is not enough for the second source.

We separate the known part of a path from the new part. We first
route to the boundary by a minimum-cost flow, charging a source
only for distance beyond its nearest closed vertex. We then run
a short search from the boundary. This search can incur a constant
factor in distance. A doubling rule at the boundary controls the
amount returned to the sources when a search runs out of nearby
vertices.

\begin{theorem}\label{thm:one}
At $p=1$ an integral optimal flow, absorption and potential can
be found using $O(\tau)$ queries on every execution and
$\Ot(\tau)$ work in expectation and with probability at least
$1-N^{-A}$ for any fixed $A>0$.
\end{theorem}

All optimization in this section uses Theorem~\ref{thm:mcf}.
Scaling flow amounts to integers does not change prices.

\subsection{Charging one more step at closed vertices}

For a proper open set $H$ and $\lambda\in[1/2,1]$ use ordinary
capacities
\[
      c_v=c_v(H,\lambda)=
        \begin{cases}\lambda d_v&v\in H,\\
                      \lambda d_v/2&v\notin H.\end{cases}
\]
At each closed vertex also allow unlimited absorption at cost one
per unit. Write $x$ for an optimal price and $b_s$ for the amount
of source $s$ reaching this extra absorption. We call $b$ the
excess. It is indexed by the \emph{original sources}. The dual is
\begin{equation}\label{eq:capped}
     \max\,(\Delta-c)^\top x,\qquad
     x\ge0,\quad |\partial_e x|\le1,\quad x|_{V\setminus H}\le1 .
\end{equation}

We solve this problem on the known graph, including all sources.
Use both directions of each exposed edge with cost one. Add arcs
to ground for the two kinds of absorption. All unbounded
capacities and all capacities above $\tau+1$ can be replaced
by $\tau+1$. Each component containing a source has access to
a closed vertex. After normalizing prices at ground, take their
positive parts. The transport and extra absorption arcs are
unsaturated at optimum since the transport is acyclic. Hence
the prices are feasible in~\eqref{eq:capped}. A vertex with
positive price fills its ordinary capacity, and any used extra arc
has price one at its tail. Every used transport arc has price
drop one, since absorption at the end of its path has nonnegative
price even before clipping. Extending prices by zero preserves
feasibility on every missing edge, which joins two closed vertices.
This proves optimality also on the full graph. To obtain $b$,
mark the extra absorption and follow it backwards through the
acyclic flow in increasing price order. Split marked amounts
arbitrarily among incoming flow and local supply, respecting their
amounts and the common grid. This needs no list of paths.

Write $R_s(H)=\dist(s,V\setminus H)$. The distances are obtained
by a multi-source breadth-first search on the known graph.
If $b_s>0$, a used path to an extra arc and the Lipschitz
bound give
\begin{equation}\label{eq:offset}
       x_s=1+R_s(H),\qquad
       x_v=1\quad\text{at every nearest closed vertex }v .
\end{equation}
Indeed the used path has length $x_s-1$ and cannot be shorter
than $R_s(H)$.

\stitle{Which rows are opened directly?}
After a solve open all positive closed vertices. Over all solves,
even with different $\lambda$, these openings cost volume at
most $4\tau$. If $\vol(V)\le4\tau$ this is immediate. Otherwise
take a greatest optimal nonnegative price $z$ for ordinary
capacity $d/4$ on the full graph, without any extra arcs. It
exists since the optimum set is compact and closed under
coordinatewise maxima. Compactness follows by subtracting the
minimum price and using the positive spare capacity. Closure
follows since minimum and maximum preserve the Lipschitz bound
and the objective is linear. Now $x\wedge z$ is feasible
in~\eqref{eq:capped} and $x\vee z$ in the full problem.
Since $c\ge d/4$, the sum of the two objectives cannot decrease
under these replacements. Hence both remain optimal, and
$x\le z$. Every positive vertex of $z$ absorbs $d_v/4$.

\begin{lemma}[Comparison of two solves]\label{lem:one-comparison}
Let $x,b,c$ be an earlier solution and $y,b',c'$ a later one,
with nondecreasing $\lambda$ and open sets. Suppose all positive
closed vertices of the earlier solve have opened.
For $S=\{y>x\}$ we have
\begin{equation}\label{eq:one-comparison}
       \|b'\|_1+c'(S)\le\Delta(S)\le c(S)+b(S).
\end{equation}
\end{lemma}
\begin{proof}
An earlier used path starting in $S$ stays there, since $x$
drops by one and $y$ can drop by at most one. This gives the
upper bound. A later used path ending in $S$ starts there by
the same argument backwards. Every vertex of $S$ has positive
later price and fills its later capacity. Every later extra
arc in use lies in $S$, since its vertex is still closed and
had earlier price zero. This gives the lower bound.
\end{proof}

\subsection{The distance still to be explored}

Take $J$ the smallest power of two at least $100\log_2 N$. Use
$J$ blocks with consecutive multipliers $\lambda_j=1/2+j/(2J)$.
Start with no open rows. A block has $k$ stages and starts
with counters reset to zero. The counters work as in
Proposition~\ref{prop:batch}, with $\chi=100/k$. We take $k$
a sufficiently large polylogarithm that $\chi\le1$ and the
overrun on opening an ordinary row is at most one. We keep all
openings between blocks. Whenever the entire graph opens, solve
the original problem directly.

At stage $i=0,\ldots,k-1$ let $H_i$ be the current open set.
Use the lower multiplier of the block to compute $x_i,b_i$
on $H_i$. Open all positive closed vertices. Run the search
described below with supply $b_i$ and use the resulting open
set as $H_{i+1}$. Let $Y,b_k$ be the solution on $H_k$ at
the upper multiplier, reused at the next block. Write
$B_i=\|b_i\|_1$ and $\beta=B_0$. Stop on zero excess as
described in Section~\ref{sec:one-recover}.
Lemma~\ref{lem:one-comparison}
gives $B_{i+1}\le B_i$. The analysis allows any optimal
solutions and any of the path assignments above.

We will prove $B_k\le0.9\beta$. Assume to the contrary that
$B_k>0.9\beta$. Put $S_i=\{Y>x_i\}$. By
Lemma~\ref{lem:one-comparison}, $b_i(S_i)>0.9\beta$. Applied
to the first and last solves, it gives
\[
    \vol(S_0)\le4J\beta,\qquad \Delta(S_0)\le(4J+1)\beta ,
\]
since capacities increased by at least $d/(4J)$. Call a vertex
\emph{useful} if $Y_v>1$. Any useful vertex credited during the
block was closed initially and open finally, so lies in $S_0$
and gained at least $d_v/4$ in capacity. Again
by~\eqref{eq:one-comparison}, the volume of these vertices is
at most $4\beta$. The total counter increments at useful vertices
are therefore at most $8\beta$, including overruns.

Write $R_s(i)=R_s(H_i)$ and $g_s(i)=Y_s-R_s(i)$. Fix
$\Lambda=4096$. For $s\in S_i$ with $b_i(s)>0$, \eqref{eq:offset}
gives $s\in S_0$ and $g_s(i)\ge2$ by integrality.
Call such an occurrence good if
\begin{equation}\label{eq:one-good}
      R_s(i+1)-R_s(i)\le g_s(i)/(2\Lambda).
\end{equation}
At every bad occurrence the positive gap $g_s$ falls by a
fraction at least $1/(2\Lambda)$ or becomes nonpositive. It never
increases. The prices are at most $1+4\tau$, since each positive
vertex absorbs at least $1/4$ and closed prices are at most one.
Thus there are $O(\Lambda\log N)$ bad occurrences per source.
Using $b_i(s)\le\Delta_s$ on $S_0$, their total mass over all
stages is $O(\Lambda J\beta\log N)$. For sufficiently large
$k= \Omega(\Lambda J\log N)$ at least half the stages have good
occurrences of mass at least $0.8\beta$.

At a good occurrence all nearest closed vertices open by
\eqref{eq:offset}, so $R_s(i+1)-R_s(i)\ge1$ and
$g_s(i)\ge 2\Lambda$. There is a power of two $P$ such that
\begin{equation}\label{eq:one-witness}
    R_s(i+1)\le R_s(i)+P,\qquad
                     Y_s\ge R_s(i)+\Lambda P .
\end{equation}
Take the first power of two at least $g_s(i)/(2\Lambda)$.
The first inequality says that there is still a destination
near the old boundary. The second implies that spending even
at an earlier, smaller scale will be useful.

\subsection{Assigning supply to the boundary}\label{sec:ports}

At one stage start with the remaining supply $b_i$.
Try $P=1,2,4,\ldots$ up to the first power of two above $1+4\tau$,
in order. Carry only the unspent supplies to the next scale. The
following lemma specifies the inner search. All quantities in
it are before the ordinary counter multiplier $\chi$.

\begin{lemma}[Search from boundary vertices]\label{lem:absolute}
Let $a$ be nonnegative supplies of total $A_0\le\tau$ at known
vertices, possibly closed. Each amount is a multiple of
$\omega_0=2^{-\lceil20\log_2 N\rceil}$. In $\Ot(\tau)$ work
with high probability, a search at scale $P$ assigns total
credit $A_0$ to ordinary vertices closed at the time of credit
and private exits $\bar u$, one per source $u$ of $a$.
Write $Q$ for these credits, $L$ for the sources still within
distance $P$ of the closed set at return, and $\eps_0=1/1024$.
Then
\begin{align}
 \sum_u(Q_{\bar u}-a_u)_+&\le\eps_0 A_0,&
 \sum_{u\in L} Q_{\bar u}&\le 2\eps_0 A_0 .\label{eq:absone}
\end{align}
The search reports the private credits. There is a flow
$G$ with $BG=a-Q$ and
$\sum_{\rm ordinary}|G_e|\le16P A_0$. Ordinary credits increment
the counters by $\chi$ times their values, with overrun bounded
as in Proposition~\ref{prop:batch}. The time bound assumes its
initial size and counter bounds.
\end{lemma}

We prove the lemma in Section~\ref{sec:abs-search}.
It controls the cost from a port using the ordinary graph
distance. We now show how to remove the much larger offset
$R_s(i)$ before invoking it.

\stitle{The fixed graph of a scale.}
At entry to a scale open all closed vertices with counters at
least $d_v/2$. Thereafter during this scale open rows only at
the full threshold. Freeze a copy of the known graph at this
point, with open set $H'$. Call its closed neighbors of $H'$
the \emph{ports}. Every source of $b_i$ was opened by the
direct test. A port $u$ remains live while its distance to the
current closed set is at most $P$, allowing distance zero.
We test this by breadth-first search on the currently known
graph. A port that ceases to be live never becomes live again
at this scale.

If some vertex $w$ stays closed up to scale end at distance
at most $R_s(i)+P$ from $s$, take the first vertex $u$ outside
$H'$ on a shortest path from $s$ to $w$. Then
\begin{equation}\label{eq:one-port}
    \dist_{\rm frozen}(s,u)\le R_s(i)+P,\qquad
                           \dist(u,w)\le P .
\end{equation}
Indeed the prefix already has length at least $R_s(i)$.
Thus $u$ is a port live through the whole scale.

\stitle{One trial.}
Start each port with weight $w_u=1/2$. Perform
$l=\lceil\log_2(2+\tau)\rceil+204$ trials at the scale, or
stop if no supply remains. In a trial assign remaining supplies
to live ports with capacities $w_u$. For this assignment use
a minimum-cost flow on the frozen graph. A source has its own
entry node which can send directly to ground at cost $2P$
or enter the graph at $s$ for free. Live ports have arcs to
ground of capacity $w_u$ and cost zero. A directed traversal
$vw$ costs
\[
           1+R_w(i)-R_v(i)\in\{0,1,2\},
\]
where the distances are zero outside $H_i$. Other arcs have
capacity $\tau+1$. Every assigned path from $s$ to $u$ has
length at most $R_s(i)+2P$, since otherwise direct rejection
is cheaper. Whenever some supply at $s$ is rejected, every live
port at frozen distance at most $R_s(i)+P$ must be full, since
the corresponding path costs at most $P$. Every directed cycle
in the graph has strictly positive cost.

Let $a_u$ be the amount assigned to $u$. Increase $w_u$ by
$a_u$ even if some of it will be returned. Run
Lemma~\ref{lem:absolute} on $a$. Return $\min(a_u,Q_{\bar u})$
and spend the rest. Pass the spent amounts backwards through
the acyclic assignment to the source entries, splitting as in
the calculation of $b_i$. The remaining amount at a source is
the rejected amount plus its share of returns. Round it down
to the grid $\omega_0$. Use these amounts in the next trial.
The assignments, including the updated port weights, use that
grid since $4J$ divides its denominator for large $N$.
All rounding losses in the stage total at most $\beta/100$
since a positive $\beta$ is at least $1/(4J)$ and only
$O(\tau\log^2 N)$ amounts are rounded. No particular rule
for splitting spent amounts is needed.

\begin{lemma}[Total amount assigned]\label{lem:returns}
Let $A$ be the sum of all assignments in the stage, counting
repetitions, and $Z$ the total spent. Then
\[
  \sum Q_{\rm ordinary}\le Z\le B_i,\qquad A\le4Z .
\]
Here the sum ranges over all trials and scales.
\end{lemma}
\begin{proof}
The first inequalities follow from conservation in each search
and the fact that spent mass is never reused. Divide assignments
according as their ports are still live at trial end or cease
to be live during the trial. The first kind has total
$A_L\le Z+2\eps_0 A$ by~\eqref{eq:absone}. Each assignment
of the second kind is the last one to that port in its scale.
It is bounded by the initial $1/2$ plus all the port's earlier
assignments, which were of the first kind. A port of the second
kind opened inside this scale. It entered with counter less than
$d_u/2$, and thus required at least $1/2$ in new ordinary
credits before scaling. Distinct such ports use disjoint credits,
even across scales, since no vertex closes again. The second
kind therefore has total at most $Z+A_L$. We conclude
$A\le 3Z+4\eps_0 A$, giving $A\le4Z$.
\end{proof}

\begin{lemma}\label{lem:one-progress}
The last excess of a block has mass $B_k\le0.9\beta$.
\end{lemma}
\begin{proof}
Continue under the contrary assumption and take a stage with
good mass at least $0.8\beta$. For each good source use its
scale in~\eqref{eq:one-witness}. By~\eqref{eq:one-port} it
has a port $u$ live throughout that scale. Every trial rejecting
any amount from this source fills $u$ and doubles $w_u$.
There are at most $\lceil\log_2(2+\tau)\rceil+2$ such trials,
since a weight larger than $\tau$ cannot be filled.
In at least $200$ trials the entire remaining amount of the
source is assigned. Its residual at the end of the scale is
at most its share of the returns in each such trial. This is
also true when the residual is zero, with unused trials padded
by zeros. Summing over the sources, each used at just one scale,
the total residual is at most $A/200\le\beta/50$. Including
rounding, at least $0.7\beta$ is spent from sources $s$ at scales
$P$ satisfying $Y_s\ge R_s(i)+\Lambda P$.

In such an assignment the port reached has $Y_u\ge(\Lambda-2)P$ by
the path length bound. For a trial at scale $P$ use the
$1$-Lipschitz test
\[
           V_v=\min((Y_v-1)_+,\Lambda P/2),\qquad V_{\bar u}=V_u .
\]
The test vanishes off the useful ordinary vertices and equals
$\Lambda P/2$ on every port reached by the indicated assignments.
Test $BG=a-Q$ in Lemma~\ref{lem:absolute} by $V$. A port
spending a positive amount has $a_u-Q_{\bar u}$ equal to
that amount. The negative contributions cost at most
$\eps_0 A_0 \Lambda P/2$ by~\eqref{eq:absone}. Thus the ordinary
credits at useful vertices are at least the indicated spending
minus $(\eps_0+32/\Lambda)A_0$. Summing and using $A\le4\beta$
leaves at least $\beta/2$. At least $k/2$ stages therefore
pay a total of $k\chi\beta/4=25\beta$ to useful counters,
contradicting the bound $8\beta$.
\end{proof}
\subsection{Implementing the short search}\label{sec:abs-search}

\begin{proof}[Proof of Lemma~\ref{lem:absolute}]
Assume $A_0>0$. Use the time recursion of
Section~\ref{sec:recursion} with
\[
       h=\lceil64\log_2 N\rceil,\qquad
       p_0=1+1/h,\qquad q_0=h+1,\qquad P'=4P .
\]
Here $h$ denotes an integer, not the scalar energy function.
Use unit ordinary conductances and private conductances
$w_{u\bar u}=a_u/(P')^h$. Include a private edge even when its
port starts closed, leaving it dormant until needed. We will
obtain~\eqref{eq:criterion} with $p_0,P',a,\eps_0$ in place of
$p,P,b,\varepsilon$. The constants in the fixed-exponent
theorems cannot be used directly. We first give the deductions
and then verify the uniform bounds needed by the recursion.

At a reference solve each ordinary edge carries at most $\tau$
by acyclicity. Its absolute drop is at most $\tau^{1/h}\le2$.
A port within distance $P$ of a vertex still closed at return
therefore has price at most $2P$ at every reference solve.
Its private exit receives at most $2^{-h}a_u$ by
\eqref{eq:private}, including zero if the port itself is closed.
The same identity bounds every private reference exit by $a_u$.
As in Section~\ref{sec:discovery}, H\"older on the private edges
bounds the sum of deviations from the average private exits by
$\eps_0 A_0$. This proves~\eqref{eq:absone}.

Only exposed edges are needed in the witness $G$ in
Lemma~\ref{lem:discount}. Indeed a bottom solve is zero on
dormant edges, and a reverse transfer changes only the compressed
part, leaving the common graph unchanged. Equivalently one may
restrict the ordinary graph retrospectively to all rows exposed
by the end of the call. This preserves every reference solve.
There are at most $N^4$ relevant edges by the counting argument
of Section~\ref{sec:recursion}. Since $A_0\ge\omega_0$,
\[
     \sum_{\rm ordinary}|G_e|
       \le (N^4)^{1/q_0} (1+\eps_0)(4P A_0)^{1/p_0}
       \le16P A_0 .
\]

\stitle{Compression by distances.}
Write $\ell_e=w_e^{-1/q_0}$. On any exposed graph of the
indicated size the flow norm is between
$\frac12\sum\ell_e|f_e|$ and $\sum\ell_e|f_e|$.
For zero divergence on the eliminated vertices we need only
preserve terminal distances within a polylogarithmic factor.
Indeed decompose a flow into paths between terminals after
deleting cycles, and reroute each path between its endpoints.
This gives the required norm comparison in both directions.
A common dormant graph may be attached by transferring only
the exposed part.

Round lengths upwards to powers of two. At each dyadic radius
$r$ from the shortest length through $m$ times the largest
rounded length, including the next dyadic value, take the
random partitions in the first paragraph of the proof of
Lemma~\ref{lem:cover}. With high probability every ball of
radius $r$ lies in a part of weak diameter $O(r\log N)$
in some partition at that radius. In each part having terminals
join all of them to one of those terminals by a star of dyadic
length $O(r\log N)$ chosen above the diameter bound. Orient
towards the center. No terminal distance decreases, and the
first radius at least a given finite distance gives stretch
$O(\log N)$. Components are treated separately. This construction
uses no free vertices, and its outdegree is at most the number of
radii times the number of partitions per radius. Converting
new lengths back to conductances by $\ell^{-q_0}$ uses integer
powers. The initial logarithmic range of lengths is $O(\log N)$.
In one level the largest length increases by at most a polynomial
factor in $N$ and the smallest decreases by at most a polynomial
factor, including the gate changes. Hence the logarithmic ranges
of lengths and weights are respectively $O(\log^2 N)$ and
$O(\log^3 N)$. Dyadic upper estimates of lengths can be computed
by comparisons with integer powers. Thus the outdegree, number
of weight classes, transfer factors and work per input record
are polylogarithmic. The gate comparisons of
Section~\ref{sec:recursion} have absolute constants when
$1<p_0\le2$.

\stitle{Uniform convexity.}
For $j(t)=|t|^{p_0}/p_0$, integration along a segment gives
\[
       D_j(v,u)\ge
       \frac{(v-u)^2}{2h(|v|+|u|)^{2-p_0}}
\]
with value zero at $v=u=0$. Thus the proof of
Lemma~\ref{lem:sumflow} gives
$\sum_{j<K}\|f_{j+1}-f_j\|_w^2\le 8h\|f_K\|_w^2$.
With $S\ge1$ bounding the product of transfer factors,
choose $K$ a power of two large enough that
$2S\sqrt{8h/K}\le\eps_0/2$. This is still polylogarithmic.
The additive errors follow the same recurrence as in
Section~\ref{sec:recursion}. Take norm error
$\nu_0=2^{-C\lceil\log_2 N\rceil^3}$ per solve with $C$
sufficiently large. Then the root additive error is at most
$\eps_0(P'A_0)^{1/p_0}/2$ since $A_0\ge\omega_0$.

\stitle{Solves at the varying exponent.}
Lemma~\ref{lem:midpoint} has no exponent dependence. For
$R=\tau+1$ the costs $j_e(t)=w_e^{1-p_0}|t|^{p_0}/p_0$ on
$[-R,R]$ have Lipschitz bound $L=(W_0 R)^{1/h}$ in the
notation of Section~\ref{sec:repair}. By the preceding convexity
bound a cost error $\xi$ gives
\[
  \|f-f^*\|_w^2\le 2h\xi
     \big(2m^{1/p_0}W_0^{1/q_0}R\big)^{2-p_0}.
\]
Choose $\xi$ to give norm error $\nu_0$ and a common dyadic
grid $\rho$ as in Section~\ref{sec:repair}, with uniform bounds
over all solves. The logarithms of $1/\xi,1/\rho,1/\sigma$
are $O(\log^3 N)$, where $\sigma$ is the slope grid.
The varying powers do not need an oracle. All conductances
are dyadic, and
$(p_0 j_e(t))^h=|t|^{h+1}/w_e$.
Bisection with integer powers gives each endpoint cost to error
at most $\rho\sigma/8$ in polylogarithmic work. Thus the
chord slopes can be rounded with absolute error $\sigma$
even on the shortest interval. The integral minimum-cost flow
instances have polylogarithmic bit lengths and near-linear
size. Only the primal flows are needed. Counter balances need
not be on this grid, since only supplies for new root calls
are rounded down to $\omega_0$.

All arguments on simultaneous payments, clocks and the sum
of exposed sizes apply without change. In fact the compressed
graph has no new free vertices, so its initial active size
is zero. This proves the lemma.
\end{proof}

\subsection{Recovery and query bound}\label{sec:one-recover}

The direct tests open volume at most $4\tau$. By
Lemma~\ref{lem:returns} the counters receive at most
$\chi\beta$ per stage. Each counter opening costs at most twice
its accumulated payments, including the openings at half
threshold. Hence the volume opened by counters in a block is
at most $200\beta$. By Lemma~\ref{lem:one-progress} these
bounds sum to at most $2000\tau$. Even the crude bound
$\beta\le\tau$ gives $\Ot(\tau)$ records before using the
progress lemma. All solves, breadth-first searches, counter
scans between scales, and the work of Lemma~\ref{lem:absolute}
are on graphs of this size or are charged by its recursion.
There are polylogarithmically many stages, scales and trials.

The final excess is at most $\tau(0.9)^J<1/(4J)$ for large $N$,
so it vanishes by integrality on the grid $1/(4J)$. At any solve
with zero excess we can finish immediately. Its primal uses no
extra arc, so its price $x$ is optimal on the full graph at
capacities $c$. There exists an optimum price $z$ for the true
capacities $d$ with $z\le x$. Indeed apply the minimum and
maximum argument of Section~\ref{sec:transport} with $c\le d$,
giving the smaller price to the problem with capacities $d$.
Open the remaining positive rows of $x$, also charged to
the direct tests. Now $z$ vanishes off the open set.

Solve two transport instances on the known graph, one at $d$
and one with closed capacities increased to at least $\tau+1$.
The first contains an original optimum since every used edge
has a positive endpoint of $z$. The second has the same value
by the dual point $z$. Use the integral primal of the first
and the integral prices of the second, clipped as in
\eqref{eq:capped}. They vanish on closed vertices by slackness.
Extension by zero gives equality of the original primal and
dual, verified on the known graph. The positive price support
has volume at most $\tau$, every used edge has a positive
endpoint, and at most $\tau$ vertices absorb a positive
integer amount.

Enforce a volume cap of $2010\tau$ and a work cap on the fast
attempt. A union bound makes failure or timeout have probability
at most $N^{-A-3}$. For the fallback, start again with
$\lambda=1$ and repeat the direct test alone. Whenever the
excess is positive some positive closed row opens. There are at
most $4\tau$ such openings by the same comparison with $d/4$,
and the fallback takes $\Ot(\tau^2)$ expected work. It uses
only verified minimum-cost flows and also handles bounded $N$.
This proves Theorems~\ref{thm:one} and~\ref{thm:local}.

\end{document}